\documentclass[11pt,a4paper,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,mathtools,microtype}
\usepackage[margin=27mm,top=26mm,bottom=26mm,headheight=15pt,headsep=16pt]{geometry}
\usepackage{fancyhdr}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdfauthor={Daniel Kmita and Carlos Lizama},
  pdftitle={The square and fractional powers of sectorial quasinilpotents},
  pdfsubject={Invariant subspaces of fractional powers of sectorial operators},
  pdfkeywords={invariant subspaces, fractional powers, sectorial operators, quasinilpotent operators}
}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\Lat}{\operatorname{Lat}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\HH}{\mathcal H}

\newcommand{\FF}{\mathcal F}
\newcommand{\PP}{\mathcal P_0}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\wh}{\widehat}

\newcommand{\KL}{\cite{KL}}

\newcommand{\Real}{\operatorname{Re}}
\newcommand{\Imag}{\operatorname{Im}}
\allowdisplaybreaks[2]
\title{The square and fractional powers of\\[2pt] sectorial quasinilpotents}
\author{Daniel Kmita\textsuperscript{1} and Carlos Lizama\textsuperscript{2}}
\date{}
\makeatletter
\renewcommand{\maketitle}{%
  \thispagestyle{plain}
  \begingroup
  \centering
  {\LARGE\bfseries \@title\par}
  \vspace{7pt}
  {\large \@author\par}
  \vspace{4pt}
  {\footnotesize
  \textsuperscript{1}\,Departamento de Matem\'atica, Universidade Federal de Santa Catarina, Florian\'opolis, SC, Brazil\par
  \textsuperscript{2}\,Departamento de Matem\'atica y Ciencia de la Computaci\'on, Universidad de Santiago de Chile, Santiago, Chile\par
  \vspace{2pt}
  \textsuperscript{1}\,\href{mailto:danieljkm77@gmail.com}{\texttt{danieljkm77@gmail.com}}\qquad
  \textsuperscript{2}\,\href{mailto:carlos.lizama@usach.cl}{\texttt{carlos.lizama@usach.cl}} (corresponding author)\par}
  \endgroup}
\makeatother

\begin{document}
\maketitle

\begin{abstract}
For each real $\alpha>1$ we construct a sectorial quasinilpotent
contraction $T$ on a separable infinite-dimensional complex Hilbert space
such that $T^s$, for $s>0$, has a nontrivial closed invariant subspace
if and only if $s\in\alpha\N$. All these exceptional powers leave a
common nontrivial closed subspace invariant. Every other positive real
power generates the same norm-closed unital algebra as $T$. In particular,
$T^{\sqrt{2}}$ can have a nontrivial closed invariant subspace even when
every positive integer power of $T$ is transitive.
At the critical sectorial angle $\pi/\alpha$ we prove that a
log-log integrability condition on the resolvent suffices to recover
a quasinilpotent operator from its $\alpha$th power by polynomial
approximation in norm. We show that the threshold for recovery in
a scale of doubly exponential bounds is sharp even for compact operators.
\end{abstract}

\begin{quotation}
\end{quotation}

\section{Introduction}

Let $T$ be a bounded operator on a separable infinite-dimensional complex
Hilbert space $H$. If $T^2$ has a nontrivial closed invariant subspace,
must $T$ have one? Halmos posed this question in 1970
\cite[p.~898]{Hal}. It is known as the $T^2$-problem. Throughout,
a nontrivial subspace is one that is neither $\{0\}$ nor the whole space.

Suppose that $M$ is a nontrivial closed subspace invariant under $T^2$.
The smallest closed $T$-invariant subspace containing $M$ is
$\overline{M+TM}$. Indeed, every such subspace contains $TM$, and
\[
 T(M+TM)=TM+T^2M\subseteq TM+M.
\]
The difficulty is that $\overline{M+TM}$ may be all of $H$.

Even in that case a different subspace may work. On $H=K\oplus K$
let $T$ interchange the coordinates. Its square is the identity, so
we can take $M=K\oplus\{0\}$. Then $M+TM=H$, yet $T$ fixes every
vector on the diagonal $\{(x,x):x\in K\}$.

Badea and O'Loughlin \cite[Theorems~A and~C]{BO} constructed two
quasinilpotent contractions for which $T^2$ has a nontrivial closed
invariant subspace and $T$ has none. Their examples exhibit a precise
parity pattern. Invariance under $T^2$ implies invariance under every
positive even power by iteration. In both examples every positive
odd power is \emph{transitive}, meaning that its only closed invariant
subspaces are $\{0\}$ and $H$.

What happens between the integers? We consider bounded sectorial
operators, for which resolvent estimates allow us to define fractional
powers even when the spectrum consists of zero alone. The Balakrishnan
integral \cite{Bal} defines $T^s$ for $0<s<1$, and multiplication
by integer powers gives all positive real powers. This leads to the
$T^\alpha$-problem.

\begin{quote}
\emph{Let $T$ be a bounded sectorial operator and let $\alpha>0$.
If $T^\alpha$ has a nontrivial closed invariant subspace, must $T$
also have one?}
\end{quote}

We prove that the answer is \emph{yes for $0<\alpha\le1$} and
\emph{no for every $\alpha>1$}. In particular, Halmos's question
has a negative answer even for sectorial quasinilpotents.

For $\alpha=1/n$ the affirmative answer follows by iteration, since
$(T^{1/n})^n=T$. For the remaining exponents in $(0,1)$ we recover
$T$ as a norm limit of polynomials in $T^\alpha$. Every closed
$T^\alpha$-invariant subspace is invariant under these polynomials
and hence under their limit.

For $\alpha>1$ the parity pattern suggests a sharper question. If a
nontrivial closed subspace is invariant under $T^\alpha$, it is also
invariant under
\[
 T^\alpha,\quad T^{2\alpha},\quad T^{3\alpha},\quad\ldots
\]
by the product law $T^{k\alpha}=(T^\alpha)^k$. Can these be the
\emph{only} positive real powers of $T$ with a nontrivial closed
invariant subspace?

For each $\alpha>1$ we construct a single sectorial quasinilpotent
contraction $T$ for which this list is exact. We call the exponents
on the list \emph{exceptional} for $T$. All the exceptional powers
share a nontrivial closed invariant subspace, and every other positive
real power is transitive.

For $\alpha=2$ we recover the parity pattern of Badea and O'Loughlin
within the sectorial class. To see what the extension to real powers
adds, consider two exponents between one and two. Since $T^3$ is
transitive, so is $T^{3/2}$. Indeed, any closed subspace invariant
under $T^{3/2}$ is invariant under its square $T^3$. The same
argument fails for $T^{4/3}$.
Its cube is $T^4$, which does have a nontrivial closed invariant
subspace. In fact, the only integer powers of $T$ reached by
iterating $T^{4/3}$ are $T^4,T^8,T^{12},\ldots$, all of them even.
Our result shows that $T^{4/3}$ is transitive, as is every power
of order strictly between one and two.

For irrational $\alpha$ the distinction is sharper still. No positive
integer multiple of $\alpha$ is an integer. Take $\alpha=\sqrt2$.
Every positive integer power of $T$ is transitive, yet $T^{\sqrt2}$
has a nontrivial closed invariant subspace. Now choose $\alpha=\sqrt3$
and call the resulting operator $S$. For every positive integer $n$,
the operators $T^n$ and $S^n$ have exactly the same closed invariant
subspaces, namely $\{0\}$ and $H$. But $S^{\sqrt2}$ is transitive,
since $\sqrt2$ lies below the first exceptional exponent for $S$. Even complete
information about the invariant subspaces of all integer powers
cannot decide what happens at the single exponent $\sqrt2$.

The first exceptional exponent alone tells us little about the
next one. The semigroup construction of
Kmita and Lizama \cite[Theorems~E and~F]{KL} gives an invertible
sectorial contraction for which \emph{every} exponent from $\alpha$
onwards is exceptional. For our quasinilpotent operator
every power of order strictly between $\alpha$ and $2\alpha$ is
transitive. This is the longest possible gap, since $T^{2\alpha}$
is the square of $T^\alpha$. Moreover,
in the semigroup example two exceptional powers may have no nontrivial
closed invariant subspace in common. Here one subspace works for
them all.

The size of the sector helps explain when a counterexample is
possible. Although the spectrum of a quasinilpotent operator lies in
every sector, the sectorial angle also records the growth of the
resolvent outside the sector. If this angle is less than $\pi/\alpha$,
we can recover $T$ from $T^\alpha$ by polynomial approximation.
For every larger angle below $\pi$ we construct a counterexample.

What happens at the critical angle $\pi/\alpha$? For quasinilpotents
we can still recover $T$ if the resolvent grows sufficiently slowly
as we approach the boundary rays. We also give a compact example
in which $T^\alpha$ has a closed invariant subspace that $T$ does
not preserve. Here $T$ already has nontrivial closed invariant
subspaces. Can a quasinilpotent $T$ of angle $\pi/\alpha$ be
transitive while $T^\alpha$ has a nontrivial closed invariant
subspace? This question remains open.

\subsection*{Proof outline}

Consider again the subspace $M$ in Halmos's question. If $x$ is
a nonzero vector in $M$, every even power of $T$ sends $x$ back
into $M$. If $T$ is transitive, however, the full orbit
\[
 x,\quad Tx,\quad T^2x,\quad T^3x,\quad\ldots
\]
must span a dense subspace. Indeed, its closed linear span is a
nonzero closed $T$-invariant subspace. To obtain a counterexample we must ensure
this density for \emph{every} nonzero starting vector, while for
\emph{one} of them the even terms alone must fail to span a dense
subspace.

The first step is to replace the square by the cube. This choice
has a geometric explanation. Our estimates require two distinct rays
in the open right half-plane that a power map sends to the same ray.
Squaring would require opposite rays, which cannot both lie in that
half-plane. Cubing sends the rays at angles $-\pi/3$ and $\pi/3$
to the negative real axis.

We construct $Q$ as a norm limit. After the initial stage, each step produces
a principal block on a finite interval and two auxiliary summands. The principal block
allows us to detect pairs of vectors with suitably ordered supports
by a polynomial with zero constant term. We retain finitely many such
polynomials at each stage. Doubling the preceding interval lets us
prescribe two of their actions independently at the next stage. The
density argument uses these prescriptions on an increasing number
of orthogonal copies.

At the same time we follow a distinguished pair of vectors $x,y$.
Replacing the principal block changes the scalar moments of the pair.
One auxiliary summand corrects the contribution from the old principal
block with a relative rotation of $2\pi/3$. The other corrects the
remaining contribution without rotation. At every third power the
rotation disappears and the old moment is reproduced exactly. We
start with zero moments. In the limit $y$ is therefore orthogonal to
\[
 x,\quad Q^3x,\quad Q^6x,\quad\ldots\,.
\]
The closed linear span of these vectors is nonzero, lies in $y^\perp$
and is invariant under $Q^3$.

The two directions are $2\pi/3$ apart. Raising the corresponding
blocks to order $r$ multiplies their angular separation by $r$ modulo
$2\pi$. The directions coincide precisely at positive integer multiples
of three. On each compact set of orders avoiding these multiples we
choose the new resolvent sectors narrow enough to separate the two
directions. Exhausting the nonexceptional orders by such sets lets us
approximate $Q$ in norm by polynomials in $Q^r$ for every one of them.

To return to the square, take $A=Q^{3/2}$. The operator $A$ is
transitive since $3/2$ is not a multiple of three, and $A^2=Q^3$
has the invariant subspace just constructed. For a general
$\alpha>1$ we take $A=Q^{3/\alpha}$. By controlling the sector in
which we construct $Q$, we obtain $A^s=Q^{3s/\alpha}$ for all
$s>0$. Thus the exceptional exponents $3,6,9,\ldots$ for $Q$ become
precisely $\alpha,2\alpha,3\alpha,\ldots$ for $A$. A final rotation
and rescaling give the prescribed angle and norm without changing
the invariant subspaces of any power.

\section{The main result and the reduction to integer powers}\label{sec:reduction}

Write $\Lat(T)$ for the lattice of closed invariant subspaces of $T$
and $\mathcal A(T)$ for the norm-closed unital algebra generated by
$T$. If $S\in\mathcal A(T)$, then every closed $T$-invariant subspace
is $S$-invariant, since this holds for polynomials in $T$ and passes
to limits in norm. We use $\N=\{1,2,\ldots\}$.

For $0\le\theta<\pi$ put
$\Sigma_\theta=\{0\}\cup\{z\ne0:|\arg z|\le\theta\}$. The sectorial
angle $\omega(T)$ is the infimum of the $\theta$ such that
$\sigma(T)\subseteq\Sigma_\theta$ and $\lambda(\lambda I-T)^{-1}$ is
uniformly bounded outside each larger sector. We write $W(T)$ for
the numerical range of $T$ and take the inner product to be linear
in the first variable.

The sectorial angle gives a sufficient condition for recovering $T$
from $T^\alpha$. If $\alpha\omega(T)<\pi$,
the composition law gives $(T^\alpha)^{1/\alpha}=T$. As we show below,
$T^\alpha$ belongs to $\mathcal A(T)$ and the recovered operator
$T$ belongs to $\mathcal A(T^\alpha)$. Thus
\[
 \mathcal A(T^\alpha)=\mathcal A(T),\qquad \Lat(T^\alpha)=\Lat(T).
\]
In particular, this applies to all $0<\alpha\le1$ because
$\omega(T)<\pi$ for every sectorial $T$. For $\alpha>1$ the following
result gives counterexamples at every angle strictly between
$\pi/\alpha$ and $\pi$. We return to the critical angle in
Section~\ref{sec:critical}.

\begin{theorem}\label{th:main}
For every $\alpha>1$ and every $\pi/\alpha<\psi<\pi$ there is a
transitive sectorial quasinilpotent contraction $T$ with
$\omega(T)=\psi$ such that, for all real $s>0$,
\[
 \Lat(T^s)\ne\{\{0\},H\}\quad\Longleftrightarrow\quad s\in\alpha\N .
\]
For $s\notin\alpha\N$ one has $\mathcal A(T^s)=\mathcal A(T)$. The
exceptional powers have a common nonzero proper closed invariant subspace.
\end{theorem}

The construction gives more than transitivity at each exponent
$s\notin\alpha\N$. The equality of algebras means that $T$ is a
norm limit of polynomials in $T^s$. This stronger conclusion will
also determine the invariant subspaces of the associated block
operators in Section~\ref{sec:relations}.

We first isolate the integer case of the construction.
For each integer $m\ge3$ the rays at angles $\pm\pi/m$ lie in
the open right half-plane and have the same image under $z\mapsto z^m$.
The operator construction corresponding to these rays has the
following form.

\begin{theorem}\label{th:m}
Let $m\ge3$ be an integer. For every $\pi/m<\omega<\pi/2$ there is a
transitive quasinilpotent contraction $Q$ with $W(Q)\subset\Sigma_\omega$
and nonzero vectors $x,y$ satisfying
\begin{equation}\label{eq:mom}
 \ip{Q^{mk}x}{y}=0 \qquad(k=0,1,2,\ldots).
\end{equation}
Moreover $\mathcal A(Q^r)=\mathcal A(Q)$ whenever $r>0$ and
$r\notin m\N$.
\end{theorem}

The passage from $m=3$ to an arbitrary $\alpha>1$ uses two laws of
the sectorial calculus. The product law adds positive exponents.
The composition law multiplies them, subject to a restriction on the
sectorial angle. Early forms of the sectoriality and composition
results for exponents between zero and one are due to Kato
\cite[Theorem~2]{Ka} and Watanabe \cite[Theorem~1]{W}. Recovering
$B$ from $B^s$ involves both $s$ and $1/s$. For $s\ne1$ one of
these exponents exceeds one. Komatsu
\cite[Theorems~7.1, 10.3 and~10.6]{Ko} covers this case. See also
Haase \cite[Example~7.6]{HC} and \cite[Chapter~3]{HB}.

\begin{proof}[Proof of Theorem~\ref{th:main} from Theorem~\ref{th:m}]
For any bounded sectorial $B$, $\mathcal A(B)$ contains $(tI+B)^{-1}$
for every $t>0$. Indeed, the image of the resolvent in the Banach
space quotient $\mathcal B(H)/\mathcal A(B)$ vanishes for $t>\|B\|$
by the Neumann series. Analytic continuation along the positive axis
gives the assertion. For $0<r<1$
it therefore contains the Balakrishnan power \cite{Bal}
\[
 B^r=\frac{\sin\pi r}{\pi}\int_0^\infty t^{r-1}B(tI+B)^{-1}\,dt .
\]
Sectoriality gives $\|B(tI+B)^{-1}\|\le C\min(1,t^{-1})$,
using $B(tI+B)^{-1}=I-t(tI+B)^{-1}$ near zero. Splitting at
$t=1$ gives the bound $C(\sin\pi r)/(\pi r(1-r))$, so
$\sup_{0\le r\le1}\|B^r\|<\infty$ with $B^0=I$.
The holomorphic semigroup law for bounded sectorial operators
\cite[Theorem~10.1(a)--(c)]{H} gives $B^u B^v=B^{u+v}$ for $u,v>0$,
without injectivity. It follows that $B^s\in\mathcal A(B)$ for all $s>0$.
A separate composition rule applies if $s\omega(B)<\pi$. Then $B^s$
is sectorial with angle $s\omega(B)$ and $(B^s)^r=B^{sr}$ for every
$r>0$ by \cite[Remark~10.3]{H}. Taking $r=1/s$ gives
$\mathcal A(B^s)=\mathcal A(B)$, hence equality of lattices.

Take $m=3$, $s=m/\alpha$ and choose $\omega>\pi/m$ so close to
$\pi/m$ that $\omega<\pi/2$ and $s\omega<\psi$.
The numerical range bound gives $\omega(Q)\le\omega$ by the resolvent
estimate outside larger sectors. Since $0<s<m$, Theorem~\ref{th:m} gives
$\mathcal A(Q^s)=\mathcal A(Q)$. Thus $A=Q^s$ is transitive and
sectorial with angle $a=s\omega(Q)<\psi$. It is quasinilpotent since
$A^k=Q^{\lfloor ks\rfloor}Q^{ks-\lfloor ks\rfloor}$ and the final factor
is uniformly bounded. Its power $A^\alpha=Q^m$ leaves invariant
\[
 M=\overline{\operatorname{span}}\{Q^{mk}x:k\ge0\}.
\]
This space contains $x$ and lies in $y^\perp$. Necessarily $a\ge\pi/\alpha$
by the recovery argument above. For $u>0$ we have
$A^u=Q^{su}$. Thus $u\in\alpha\N$ implies $A^u M\subseteq M$, and
$u\notin\alpha\N$ implies $\mathcal A(A^u)=\mathcal A(Q)=\mathcal A(A)$.

To prescribe the angle put $t=\psi-a$. Both $e^{\pm it}A$ have angle at
most $\psi$, and at least one has angle exactly $\psi$. Otherwise choose
$0<\varepsilon<a$ small so that both angles are below $\psi-2\varepsilon$
and $\psi+\varepsilon<\pi$. For $a-\varepsilon\le|\arg\lambda|\le
a+\varepsilon$, rotate $\lambda$ and $A$ together by $t$ with the sign
of $\arg\lambda$. The absolute argument after rotation belongs to
$[\psi-\varepsilon,\psi+\varepsilon]$, and the normalized resolvent
is unchanged by the simultaneous rotation. This gives a uniform
bound on that region. Outside $\Sigma_{a+\varepsilon}$ use the estimate for $A$.
This contradicts the definition of $a$, since $\sigma(A)=\{0\}$.

For $u>0$ and $w\ne0$ with $|\arg w|<\pi-a$ one has
\[
 (wA)^u=w^u A^u .
\]
Indeed $wA$ is sectorial of angle at most $a+|\arg w|$ by rotation
of the resolvent. For $w$ in a compact subset of this open sector,
$t(tI+wA)^{-1}=\lambda(\lambda I-A)^{-1}$ with $\lambda=-t/w$ stays
uniformly bounded for $t>0$. Thus the integrand in the Balakrishnan
formula for order $0<v<1$ is bounded by a constant times
$t^{v-1}\min(1,t^{-1})$ locally uniformly in $w$. This proves holomorphy
in $w$, also for larger orders by integer multiplication. For $w>0$
substitution gives the displayed identity. The identity theorem extends it
to the whole sector. Apply this with $w=e^{\pm it}$ for the chosen sign
and then normalize by the norm. This gives $T$ and preserves the stated
properties of all its powers.
\end{proof}

For comparison with earlier constructions, suppose first that
$\alpha=p/q>1$ in lowest terms. Then $n\in\N$ belongs to $\alpha\N$
exactly when $p$ divides $n$. In particular $\alpha=3$ and $\alpha=3/2$
give the same exceptional integers, even though the two examples
differ at $s=3/2$. For $\alpha=2$ we recover the parity pattern of
Badea and O'Loughlin. Their first operator has the additional property
that all its even powers have the same invariant subspace lattice
\cite[Theorem~C(i)]{BO}.

Several other patterns occur for integer powers. On $\ell^1$, Read
\cite{Read} constructed examples in which every positive integer
power is transitive and others in which only the first is.
On Hilbert space, Kmita and Lizama \cite[Proposition~11.2]{KL}
prescribed the first intransitive power as any integer $m\ge2$,
with all subsequent integer powers intransitive. Sendall
\cite[Theorem~2.1]{S} constructed a transitive quasinilpotent whose
$m$th power is an orthogonal sum of $m$ transitive operators.
For the cyclic matrices of size $r$ in \cite[Theorem~C(ii)]{BO},
the $k$th power is transitive exactly when $\gcd(k,2r)=1$.
Lin \cite[Theorem~12.2]{Lin} has announced examples with exceptional
integers $\bigcup_{p\in P}p\N$ for any set $P$ of primes. The choice
$\alpha=4$ in Theorem~\ref{th:main} gives $4\N$, a set outside this
family since it contains $4$ and omits $2$.

When $\alpha$ is irrational, every positive integer power in
Theorem~\ref{th:main} is transitive. Earlier work on the holomorphic functional
calculus gives a useful comparison. Gallardo-Guti\'errez and Read
\cite{GR} constructed a quasinilpotent $R$ on $\ell^1$ such that
$f(R)$ is transitive for every nonconstant holomorphic germ $f$ at
zero. On Hilbert space, Kmita and Lizama \cite[Theorem~B]{KL}
proved $\mathcal A(f(Q))=\mathcal A(Q)$ for every such $f$ and a
single transitive quasinilpotent $Q$ with numerical range in an
arbitrarily narrow sector. These statements apply to $f(z)=z^n$
for $n\in\N$. For nonintegral $s>0$, the function $z^s$ has no
holomorphic germ at zero.

Even for a polynomial, local behaviour at zero matters.
Contino and Gallardo-Guti\'errez \cite[Theorem~2.1]{CG} proved that
for a quasinilpotent $R$ and $n\ge2$, the existence of a nontrivial
closed invariant subspace for $(R-\lambda I)^n$ at a single
$\lambda\ne0$ implies the same for $R$. Indeed, the map
$z\mapsto(z-\lambda)^n$ is locally invertible at zero when
$\lambda\ne0$. At $\lambda=0$ its derivative vanishes, and
Theorem~\ref{th:main} with $\alpha=n$ gives a counterexample.

\section{Fractional integration and quadratic forms}\label{sec:blocks}

To prove Theorem~\ref{th:m} we adapt the strategy of coupling
finite-dimensional blocks introduced in \cite{Cl} and developed
further in \cite{Bad,Tao}. As in \cite[\S\S2--7]{KL}, our blocks are
fractional integration operators on intervals of increasing length
with delayed finite-rank perturbations. Fractional
integration provides both angular separation and control of the
numerical range. The effect of separation on invariant subspaces
can already be seen on two copies of a single interval.

On $K_L=L^2(0,L)$ let $J^b$ denote Riemann--Liouville integration
of order $b>0$,
\[
  J^b f(t)=\frac{1}{\Gamma(b)}\int_0^t(t-u)^{b-1}f(u)\,du .
\]

On $L^2(0,1)$ these operators are the principal powers of the Volterra
operator $J=J^1$ \cite[Theorem~10.9]{H}. For every $b>0$ the closed
invariant subspaces of $J^b$ are exactly
\[
 E_a=\{f\in L^2(0,1): f=0\ \text{a.e.\ on }(0,a)\},
 \qquad 0\le a\le1.
\]
See Al Alam, Chalendar, El Chami, Fricain and Lef\`evre
\cite[Theorem~4.2]{AC} for the result on $L^p(0,1)$, $1\le p<\infty$.
A related splitting theorem for direct sums of Volterra operators
was developed by Malamud \cite{M} and Domanov and Malamud
\cite[Theorem~2.19]{DM}. In the case of two nonzero scalars with
distinct arguments, every invariant subspace of
$\lambda_1 J^b\oplus\lambda_2 J^b$ is of the form $E_a\oplus E_c$.

To see the role of the exponents, fix $\alpha>1$, let $\theta=\pi/\alpha$
and choose $0<b<1/4$ so small that $\theta+\pi b/2<\pi$. Consider
\[
 D=e^{-i\theta}J^b\oplus e^{i\theta}J^b .
\]
By \eqref{eq:four} below and rotation of the resolvent, each summand
is sectorial of angle at most $\theta+\pi b/2<\pi$. The resolvent of
$D$ is block diagonal, so the same upper bound holds for $D$.
The power identities in Section~\ref{sec:reduction} apply componentwise
and give
\[
 D^s=e^{-is\theta}J^{bs}\oplus e^{is\theta}J^{bs}\qquad(s>0).
\]
If $s\notin\alpha\N$, the two scalars have distinct arguments.
The splitting theorem therefore gives $\Lat(D^s)=\Lat(D)$.
If $s\in\alpha\N$, the scalars coincide and $D^s$ also leaves
the diagonal $\{(f,f):f\in L^2(0,1)\}$ invariant. Hence
$\Lat(D)\subsetneq\Lat(D^s)$ in this case.

This direct sum exhibits the precise set of exponents at which the
lattice changes. Both coordinate subspaces, however, are invariant at
every exponent. The construction in Sections~\ref{sec:directions}--\ref{sec:limit}
preserves the exceptional set while making every other power transitive.
It uses perturbations that move supports to the right.

An operator on $K_L$ is \emph{causal} if it preserves every
$L^2(a,L)$, viewed as a subspace of $K_L$ by extension by zero.
A \emph{delayed finite-rank operator} is a finite sum of $u\otimes v$, acting by
$f\mapsto\ip f v u$, where $u,v\in C_c^\infty(0,L)$ and
$\inf\supp u>\sup\supp v$. In a finite sum a common positive delay exists.

For $0<b<1/4$ use the norm $e_b(f)=(\Real\ip{J^bf}f)^{1/2}$. With the
unitary Fourier transform of the zero extension, \cite[(2.1)]{KL} gives
\begin{equation}\label{eq:four}
 e_b(f)^2=\cos(\pi b/2)\int_\R|\xi|^{-b}|\wh f(\xi)|^2\,d\xi,\qquad
 W(J^b)\subset\Sigma_{\pi b/2}.
\end{equation}
For completeness, the kernel
$\mathbf1_{(0,\infty)}(t)e^{-qt}t^{b-1}/\Gamma(b)$, $q>0$, induces
the Fourier multiplier $(q+i\xi)^{-b}$. As $q\downarrow0$ the kernels
converge in $L^1(0,L)$, while the Plancherel pairing is dominated by
$|\xi|^{-b}|\wh f(\xi)|^2$, integrable since $\wh f$ is bounded near
zero and square integrable. The limiting multiplier has arguments
$\pm\pi b/2$ and real part $\cos(\pi b/2)|\xi|^{-b}$, which proves
\eqref{eq:four}. Young's inequality gives
$\|J^b\|\le L^b/\Gamma(1+b)$, so $e_b(f)\le C_L\|f\|$ uniformly in $b$.
For a bounded operator $A$ with $W(A)\subset\Sigma_\nu$, $\nu<\pi/2$,
put $E_A(f)^2=\Real\ip{Af}f$. The real and imaginary parts of $A$ give
\begin{equation}\label{eq:form}
 |\ip{Af}g|\leq (1+\tan\nu)E_A(f)E_A(g),\qquad
 |\ip{(\Imag A)f}g|\leq\tan\nu\,E_A(f)E_A(g).
\end{equation}
Indeed $-\tan\nu\,\Real A\leq\Imag A\leq\tan\nu\,\Real A$, so the imaginary
form is represented on the completion for $E_A$ modulo its kernel by a
self-adjoint operator of norm at most $\tan\nu$.

\begin{lemma}\label{lem:energy}
The following facts hold on each fixed finite interval.
\begin{enumerate}
\item For a fixed finite partition, $e_b^2$ is equivalent to the sum of the
squared interval norms, uniformly for $0<b<1/4$. Multiplication by a bounded
function of bounded variation is bounded for $e_b$, uniformly in $b$.
Each such function defines a continuous functional for $e_b$.
\item If $S$ multiplies by a positive piecewise smooth function bounded above
and away from zero, with finitely many pieces and bounded variation, then
\[
 |\ip{(SJ^bS^{-1}-J^b)f}g|\leq O_S(b)e_b(f)e_b(g).
\]
\item If a bounded operator $V$ satisfies
$|\ip{Vf}g|\le M e_a(f)e_a(g)$ for some $0<a<1/4$, then
\[
 \limsup_{b\downarrow0}\ \sup_{e_b(f),e_b(g)\le1}|\ip{Vf}g|
 \leq\|V\|.
\]
\end{enumerate}
\end{lemma}
\begin{proof}
Let $P$ be the projection onto a terminal subinterval, $D=J^b$ and
$\tau=\tan(\pi b/2)$. By causality $ (I-P)DP=0$. Thus the other off-diagonal
corner is $2iP(\Imag D)(I-P)$, of form bound $2\tau$ between the two pieces
by \eqref{eq:form}. It follows that
\[
 (1-\tau)\big(e_b(Pf)^2+e_b((I-P)f)^2\big)\le e_b(f)^2
 \le(1+\tau)\big(e_b(Pf)^2+e_b((I-P)f)^2\big).
\]
Iteration proves the partition assertion. In particular $e_b(Pf)\le(1-\tau)^{-1/2}e_b(f)$, and
$[P,D]=PD(I-P)$ has form bound $2\tau/(1-\tau)$ for $e_b$.
A function of bounded variation is, up to a constant and null sets,
an integral of terminal indicators against its distributional derivative.
Integration therefore gives the multiplier bound. Since
$SDS^{-1}-D=[S,D]S^{-1}$ and $\tau=O(b)$, it also gives assertion~2. The zero extension of a function
$v$ of bounded variation has Fourier transform $O((1+|\xi|)^{-1})$.
Cauchy--Schwarz in \eqref{eq:four} bounds the norm of its functional by
$C_L(\|v\|_\infty+\operatorname{Var}v)$.

For the last assertion take $b_j\downarrow0$ and $e_{b_j}(f_j)\le1$.
The continuous representatives of $\wh f_j$ and their first derivatives are
uniformly bounded on each compact interval by the preceding functional
estimate applied to $e^{it\xi}$ and $te^{it\xi}$. Extract a locally uniformly
convergent subsequence. By Fatou the limit is the Fourier transform of
an $L^2$ function $f$ of norm at most one. Moreover for $b_j<a/2$ and $R>1$,
\[
 \int_{|\xi|>R}|\xi|^{-a}|\wh f_j|^2\,d\xi\le 2R^{-a/2}.
\]
The same tail estimate holds for the limit by Fatou. On compact
intervals the weight $|\xi|^{-a}$ is integrable. We obtain convergence
in the weighted Fourier norm of \eqref{eq:four} for $a$, hence in distributions by Cauchy--Schwarz against
Schwartz functions with reciprocal Fourier weight $|\xi|^a$. Thus $f$ is supported on
$[0,L]$ and $e_a(f_j-f)\to0$. Apply this argument successively to both
members of a sequence of almost maximizing pairs for the limsup.
Continuity of the form in $e_a$ bounds the limit by
$|\ip{Vf}g|\le\|V\|$. Here $e_a\le C_{a,L}e_b$ for $0<b<a$,
since the functional estimate bounds $|\wh f(\xi)|$ by $C_Le_b(f)$ on
$|\xi|\le1$, while $|\xi|^{-a}\le|\xi|^{-b}$ elsewhere.
\end{proof}

Following \KL, we use operators of the form
\begin{equation}\label{eq:block}
 B=e^{i\theta}(cJ^b+R),\qquad c>0,\quad b=1/l,\quad l\in\N,\quad l>4,
\end{equation}
where $R$ is a delayed finite-rank operator. These blocks are compact
causal quasinilpotents
by \cite[Lemma~2.1]{KL}. The entire resolvent $(I-zB)^{-1}$ is uniformly
bounded outside any closed sector centered at $-\theta$ of half-angle
strictly larger than $\pi b/2$. We also use \cite[Lemma~5.1]{KL} in the form
\begin{equation}\label{eq:end}
 \inf\supp f<\sup\supp g
 \quad\Longrightarrow\quad
 \ip{B^j f}g\ne0\ \text{for some }j\ge1
\end{equation}
for nonzero $f,g$, where supports are essential. Multiplication by $e^{i\theta}$
does not change the vanishing of any moment. Appendix~\ref{app:blocks}
proves the two facts used here, giving a direct estimate for the delayed
terms in the support test.

\section{Two directions in one sector}\label{sec:directions}

Fix $m,\omega$ as in Theorem~\ref{th:m}. Write $\phi=\pi/m$ and
$\zeta=e^{2i\phi}$. Choose $\phi<\nu_0<\nu_1<\cdots<\omega$ and
$0<\kappa<\min(\phi/8,(\nu_0-\phi)/4)$. For all new blocks
\eqref{eq:block} we require
\begin{equation}\label{eq:angles}
 \theta=-\phi+\xi,\qquad 0<\xi<\kappa,\qquad \pi b/2<\xi/4 .
\end{equation}
Thus both $\theta$ and $\theta+2\phi$ are strictly inside the numerical
sector of half-angle $\nu_0$, even after adding $\pm\pi b/2$.
A weight is a positive bounded piecewise smooth multiplier of bounded
variation with bounded inverse and finitely many pieces.

A stage $n$ operator on $K_L$ will have the form $X=A\oplus D$ in
interval order, with $A$ a single block \eqref{eq:block} satisfying
\eqref{eq:angles}. We call it admissible under the following conditions.
\begin{enumerate}
\item The summand $D$ is lower triangular on a finite partition into
consecutive intervals, with diagonal entries $r M B M^{-1}$ for
$r\in\{1,\zeta\}$, a weight $M$, and a block $B$ satisfying
\eqref{eq:angles}. It is similar to the direct sum of these diagonal
entries.
\item $W(X)\subset\Sigma_{\nu_n}$ and
\begin{equation}\label{eq:equiv}
 E_X(f)^2\asymp\sum_i e_{b_i}(f_i)^2 ,
\end{equation}
where the sum includes $A$ and $b_i$ is the order on interval $i$.
The comparison constants may depend on the stage.
\end{enumerate}
Every such $X$ is compact, causal and quasinilpotent. Both $X$ and $X^*$
are injective by \eqref{eq:equiv}. By Lemma~\ref{lem:energy} and
\eqref{eq:form}, the form of $X$ and of any fixed weight conjugate is
bounded for $e_a$ on the whole interval whenever $0<a<\min_i b_i$.
Indeed $e_{b_i}(f_i)\le C e_a(f_i)$ on each piece by the comparison
at the end of Lemma~\ref{lem:energy}, and its partition estimate
combines the pieces.

\begin{lemma}[Damping]\label{lem:damp}
For every $h>0$ one can choose weights $S_A,S_D$ on the two summands
such that the three operators
\[
 S_A A S_A^{-1},\qquad \zeta S_A A S_A^{-1},\qquad S_D D S_D^{-1}
\]
have norm below $h$, numerical range in $\Sigma_{\nu_0}$, and real
forms comparable to the corresponding sums in \eqref{eq:equiv}.
\end{lemma}
\begin{proof}
On each diagonal interval first undo the old weight and then
multiply by $e^{-qt}$ in local coordinates, $q\ge1$. The possible phases are $-\phi+\xi_i$ and
$\phi+\xi_i$. For the damped
fractional integral the Fourier multiplier is $(q+i\xi)^{-b_i}$ on zero
extensions, followed by restriction. Its norm is at most $q^{-b_i}$ and its
numerical angle at most $\pi b_i/2$. Its real form is bounded below by
\[
  c_i q^{-b_i}\int_\R(1+|\xi|)^{-b_i}|\wh f_i(\xi)|^2\,d\xi
 \ \geq\ c_i' q^{-b_i}e_{b_i}(f_i)^2 .
\]
For the last comparison, the high frequencies are immediate. On $|\xi|\le1$
bound $\wh f_i(\xi)$ by pairing against a fixed smooth cutoff equal to one
on the interval times $e^{it\xi}$, using Fourier Cauchy--Schwarz with the
reciprocal weight. The upper comparison with $e_{b_i}^2$ follows directly
from \eqref{eq:four}.

A delayed term becomes $(e^{-qt}u)\otimes(e^{qt}v)$. The functional estimate
in Lemma~\ref{lem:energy} bounds its form relative to $e_{b_i}$ by
$C(1+q)^2 e^{-q(\inf\supp u-\sup\supp v)}$. Hence for $q$ large all diagonal
entries have small norm, equivalent real forms and numerical angles
strictly below $\nu_0$ with a common margin. Fix such $q$. The transformed
off-diagonal forms are bounded between the corresponding interval norms
by \eqref{eq:form}, \eqref{eq:equiv} and the multiplier bound.
Multiply the weight on interval $i$ by $\delta^i$, in increasing interval
order. Each off-diagonal entry with $i>j$ acquires the factor $\delta^{i-j}$.
As $\delta\downarrow0$ both its norm and its relative form bound tend to
zero. The conclusion follows by summing the finitely many bounds.
\end{proof}

For $0<\nu<\pi/2$, membership in $\Sigma_\nu$ is equivalent to
nonnegativity of the two functionals
$L^\pm_\nu(z)=\sin\nu\,\Real z\pm\cos\nu\,\Imag z$.
For $z\in\Sigma_{\nu'}$ with $\nu'<\nu$, the inequality
$|\Imag z|\le\tan\nu'\,\Real z$ gives
$L^\pm_\nu(z)\ge\sin(\nu-\nu')\Real z/\cos\nu'$. We use this margin when adding small forms.

\begin{lemma}[Approximation in several norms]\label{lem:approx}
Let $U=U_L\oplus U_R$ be compact and causal on a finite interval, where
the two parts are complementary unions of intervals of a finite
partition. They need not be consecutive.
Suppose its form is bounded for some $e_a$, $0<a<1/4$. Let $S$ be a
fixed weight on the whole interval, $S_L$ a fixed weight on the first
part, and put
\[
 U_0=U,\qquad U_1=(\zeta S_L U_L S_L^{-1})\oplus0,\qquad
 U_2=SUS^{-1}.
\]
Suppose $W(U_j)\subset\Sigma_\nu$ for $0\le j\le2$, with
$\nu_0\le\nu<\pi/2$. The second part may be empty.

For every allowed phase $\theta$ and every $\epsilon>0$ there is a
single block $C$ of that phase and arbitrarily small order $b=1/l$
satisfying \eqref{eq:angles}, and a weight $S_R'\ge1$ on the second
part, such that, for
\[
 C_0=C,\qquad C_1=\zeta(S_L\oplus S_R')C(S_L\oplus S_R')^{-1},
 \qquad C_2=SCS^{-1},
\]
we have for all three indices
\begin{align}
 &\|C_j-U_j\|<\epsilon,\qquad W(C_j)\subset\Sigma_\nu,\qquad
 E_{C_j}\asymp e_b,\quad E_{C_j}\ge E_{U_j},\label{eq:close}\\
 &\|(C_j-U_j)^*v\|\le\epsilon E_{C_j}(v).\label{eq:adj}
\end{align}
\end{lemma}
\begin{proof}
Write $C_L$ for the bound in $e_b(f)\le C_L\|f\|$, and set
\[
 \beta=\phi+5\kappa/4<\nu_0,\qquad d=\tfrac12\cos\beta .
\]
Choose $0<c<1/3$ so small that
\[
  6c<\cos\beta\sin(\nu_0-\beta),\qquad
  3 C_L^2 c<\epsilon,\qquad 3 C_L\sqrt{c/d}<\epsilon .
\]
Approximate $U$ by a delayed finite-rank operator $P=P_L\oplus P_R$
with errors
below $c^2$ in each of the three reference expressions $U_j$, replacing
$U$ there by $P$. At this point all similarities in the reference
expressions are fixed, and the second component in $U_1$ is zero.
To construct $P$, translate the output of $U$ slightly to the right
with zero filling. The translations converge strongly to the identity
and hence uniformly on the compact closure of the image of the unit
ball under $U$. For a translation distance $d_1>0$ choose a partition
containing all the original endpoints with mesh less than $d_1/3$.
If an entry from $(a,b_0)$ to $(u,v)$ is nonzero, causality gives
$v>a+d_1$, so $u-b_0>d_1/3$. Discard entries between the two groups.
This operation takes a direct sum of two compressions, so it is
contractive and fixes $U$. Approximate the
remaining entries by finite sums of rank-one operators with smooth
vectors compactly supported inside the respective open intervals.

With $P$ fixed, choose $S_R'$ on the second part to be $e^{q(L-t)}$ in
the original interval coordinates. The strict delay in $P_R$ implies
$\|S_R'P_R(S_R')^{-1}\|<c^2$ for sufficiently large $q$. In particular
$S_R'\ge1$. Write $P_j$ for the three transforms in the definition of
$C_j$, applied to $P$. Then $\|P_j-U_j\|<c^2$ for all $j$, including
$j=1$ since the second part of $U_1$ is zero.

Set $C=P+ce^{i\theta}J^b$, a block with $R=e^{-i\theta}P$.
For the now fixed weights the forms of $U_j,P_j$ are bounded for
$e_a$ by Lemma~\ref{lem:energy}. Indeed the projections onto either
group and all weights and their inverses are multipliers of bounded
variation, as are the transformed finite-rank vectors.
Part 3 of that lemma gives
\[
 |\ip{(P_j-U_j)f}g|\le 2c^2e_b(f)e_b(g)
\]
for $b$ sufficiently small. By part 2 the remaining form in $C_j-U_j$
is $ce^{i\theta_j}\ip{J^bf}g$ up to $O(c b)e_b(f)e_b(g)$, with
$\theta_0=\theta_2=\theta$ and $\theta_1=\theta+2\phi$.
The implicit constant may be large but is fixed before $b$ is chosen.
Require the error to be at most $c^2e_b(f)e_b(g)$.

Write $\Delta_j=C_j-U_j$. By \eqref{eq:angles} the number
$z=e^{i\theta_j}\ip{J^bf}f$ belongs to $\Sigma_\beta$ and
$\Real z\ge\cos\beta\,|z|\ge\cos\beta\,e_b(f)^2$. The two errors have total form bound
$3c^2 e_b(f)e_b(g)$. By the choice of $c$ and the half-plane estimates,
\[
 \Real\ip{\Delta_j f}f\ge dc\,e_b(f)^2,\qquad
 L^\pm_\nu(\ip{\Delta_j f}f)\ge0 .
\]
This proves the sector inclusion and
$E_{C_j}^2\ge E_{U_j}^2+dc\,e_b^2$. The upper comparison follows from
the form bounds on $U_j$ and $e_a\le C_{a,L}e_b$ for $b<a$.
By \eqref{eq:form} applied to $J^b$, the whole difference form is
bounded by $3c e_b(f)e_b(g)$. Hence
\[
 \|\Delta_j\|\le3 C_L^2 c,\qquad
 \|\Delta_j^*v\|\le3c C_L e_b(v)\le3C_L\sqrt{c/d}\,E_{C_j}(v).
\]
In particular the choice of $c$ precedes those of $P$ and $S'_R$.
All restrictions on $b$ are imposed last and hold for all sufficiently
large integers $l$ with $b=1/l$.
\end{proof}

\section{Separating the actions of polynomials}

Write $\PP=\{p\in\C[z]:p(0)=0\}$. For a finite direct sum of blocks
and their rotated or similar copies, we use closed angular sectors
of half-angle slightly larger than $\pi b/2$ for the corresponding
resolvents. Their central directions are the negatives of the leading
phases, since the resolvent variable in $(I-zB)^{-1}$ is the reciprocal
of the usual spectral parameter. Similarity preserves the asserted boundedness
of the resolvent off the union. By admissibility the same holds for $X$.

\begin{lemma}\label{lem:sep}
Suppose the resolvents $(I-zB_j)^{-1}$ of finitely many quasinilpotents
are bounded off respective finite unions of sectors. If the sectors of $B_1$
are disjoint in direction from all the others, then for every $p\in\PP$,
$p(B_1)\oplus0\oplus\cdots\oplus0$ is in the norm closure of
$\{\bigoplus_j q(B_j):q\in\PP\}$. The assertion applies simultaneously
to any number of individually separated summands.
\end{lemma}
\begin{proof}
A continuous linear functional on the product space annihilating all
the polynomial tuples has component functionals
$\ell_j$ for which the entire functions
$F_j(z)=\ell_j((I-zB_j)^{-1}-I)$ sum to zero by their Taylor coefficients.
Outside its sectors $F_1$ is bounded, and inside it equals the negative sum
of the other functions, which are bounded there. Liouville's theorem
and $F_1(0)=0$ give $F_1=0$. Its Taylor coefficients show that
$\ell_1(p(B_1))=0$ for every $p\in\PP$. Hahn--Banach gives the
assertion for one summand, and addition gives it for all separated
summands.
\end{proof}

To use this separation argument for all the nonexceptional powers in
Theorem~\ref{th:m}, we first restrict the exponents to a compact set
that stays away from the exceptional values. For $n\ge1$ let
\[
 \mathcal K_n=\{r\in[1/n,n]:\operatorname{dist}(r,m\N)\ge1/n\}.
\]
These compact sets contain $1$ and increase to $(0,\infty)\setminus m\N$.
High powers of the blocks from previous stages may lose the
separation of their resolvent sectors. Growth estimates of the type
in the proof of \cite[Lemma~2.2]{KL} allow us to treat those blocks by the
Phragm\'en--Lindel\"of principle.

\begin{lemma}\label{lem:powers}
Fix $n$ and bounded sectorial quasinilpotents $V_1,V_2$ similar to finite
direct sums of rotated blocks \eqref{eq:block}. Let $C=e^{i\theta}(cJ^b+R)$
be a block as in \eqref{eq:block} satisfying \eqref{eq:angles}, and write
$B=cJ^b+R$. In particular, $c>0$ and $R$ is a delayed finite-rank
operator. Let $Z_1$ be similar to $\zeta C$. For all sufficiently
small $b$, independently of $c$, the admissible perturbation $R$
and the new similarity, and for every $r\in\mathcal K_n$ and $p\in\PP$,
\[
 (p(C),0,0,0)\ \in\
 \overline{\{(q(C^r),q(Z_1^r),q(V_1^r),q(V_2^r)):q\in\PP\}}
\]
in the maximum of the four operator norms.
\end{lemma}

\begin{proof}
First the two old resolvents $(I-zV_i)^{-1}$ are bounded by
$K\exp(K|z|^d)$ for some integer $d\ge1$. Indeed for $cJ^{1/l}$
this follows by grouping the series in residue classes modulo $l$,
using $\|J^t\|\le L^t/\Gamma(1+t)$. Inserting the delayed perturbation
gives a finite sum of products of these resolvents and polynomials
in $z$, by the finite expansion in Appendix~\ref{app:blocks}. Rotations,
similarities and finite sums preserve a bound of this form.

Uniformly for $r\in \mathcal K_n$ the two functions $(I-zV_i^r)^{-1}$ have
growth bounded by $K'\exp(K'|z|^D)$ for $D=2nd$. In fact Cauchy's
estimate at radius $j^{1/d}$ gives
$\|V_i^j\|\le K e^{Kj}j^{-j/d}$. For $j\ge2n$ put $k=\lfloor rj\rfloor$.
Then $j/(2n)\le k\le nj$ and
\[
 k^{-k/d}\le (2n/j)^{j/D}\le (2n)^{j/D}(j!)^{-1/D}.
\]
Use $(V_i^r)^j=V_i^kV_i^{rj-k}$ and the uniform bound from
Section~\ref{sec:reduction} for the last factor. Enlarging $K_1$ for the
finitely many smaller $j$ gives $\|(V_i^r)^j\|\le K_1^{j+1}/(j!)^{1/D}$. This proves
quasinilpotence and the required growth by grouping the series modulo
$D$ and using $(Dl)!\ge(l!)^D$. Of these growth parameters only $D$ enters the
choice of the new order.

Choose $0<\eta<\min\{\pi/(2D),\pi/(mn)\}$ and $b$ so small that
$n\pi b/2<\eta$. By \cite[Lemma~2.1]{KL} the unrotated $B$ has
sectorial angle at most $\pi b/2$. The scalar homogeneity formula
in Section~\ref{sec:reduction}, applied to $B$, gives
\[
 C^r=e^{ir\theta}B^r,\qquad
 (\zeta C)^r=e^{ir(\theta+2\phi)}B^r .
\]
Indeed $\pi b/2+\max\{|\theta|,|\theta+2\phi|\}<\pi/2$ by
\eqref{eq:angles}. As $r\omega(B)<\eta$, the two functions
$(I-zC^r)^{-1}$ and $(I-zZ_1^r)^{-1}$ are bounded off sectors of half-angle $\eta$ centered at $-r\theta$ and
$-r(\theta+2\phi)$. The circular distance between their central directions is
$(2\pi/m)\operatorname{dist}(r,m\mathbb Z)\ge 2\pi/(mn)$ by $r\in\mathcal K_n$,
since the distance to zero is also at least $1/n$. Thus the sectors are
disjoint in direction. The equality $\mathcal A(C^r)=\mathcal A(C)$
follows by recovery for $B$ and the two scalar factors. In particular
each $p(C)$ with $p(0)=0$ is a norm limit of polynomials $q_j(C^r)$.
Since $C^r$ is quasinilpotent by the product law and the same
integer-part estimate as above, polynomial spectral mapping gives
$|q_j(0)|=r_{\rm sp}(q_j(C^r))$ and the spectral radius is upper
semicontinuous at the quasinilpotent $p(C)$. Thus we may subtract
the constant terms.

Apply the annihilator argument of Lemma~\ref{lem:sep} to these four
operators. The first entire function $F$ is bounded outside its sector,
including its boundary by continuity. Inside that sector the second function
is bounded by disjointness. The other two functions have the growth just
proved. Their sum with the second function is $-F$, so
$|F(z)|\le K''\exp(K''|z|^D)$ there. The constant $K''$ may depend on
the particular similarities, power and functional. Since $2\eta D<\pi$,
the Phragm\'en--Lindel\"of principle bounds $F$ inside as well. Indeed in coordinates
$w$ centered on this direction, multiply by $\exp(-t w^a)$ with
$D<a<\pi/(2\eta)$ and $t>0$. The multiplier decays uniformly on large
arcs. Apply the maximum principle and let $t\downarrow0$.
Liouville's theorem and $F(0)=0$ give $F=0$. Thus the first functional
annihilates all positive powers of $C^r$, hence $p(C)$. Hahn--Banach
proves the lemma.
\end{proof}

If $r\in m\N$, the two scalar factors coincide. Then $Z_1^r$ is similar
to $C^r$, so the first two entries cannot converge to $p(C)$ and zero
unless $p(C)=0$. The moment condition in Theorem~\ref{th:m} will give
an actual invariant subspace at these orders.

We next use the separation to prescribe the action of one polynomial
on two copies of the same interval. Let $X=A\oplus D$ be admissible at
stage $n-1$. Write $U=X\oplus X$
on $K_{2L}$ and let $I_1,I_2$ denote the coordinate inclusions of the two
$A$ intervals and the two $D$ intervals, respectively. Thus
\[
 U_1=A\oplus A,\qquad U_2=D\oplus D,\qquad
 U=I_1U_1I_1^*+I_2U_2I_2^* .
\]
Hereafter subscripts 1 and 2 refer to these two groups, regardless of
their positions in the original interval. Let $S_1,S_2$ be the doubled
weights of Lemma~\ref{lem:damp} on these groups. Set
\[
 \rho_1=\zeta,\quad \rho_2=1,\qquad
 V_i=\rho_i S_i U_i S_i^{-1},\qquad
 W_1=I_1 V_1 I_1^*,\quad W_2=\widehat S_2 U\widehat S_2^{-1},
\]
where $\widehat S_2$ equals $S_1$ on group 1 and $S_2$ on group 2.
A second full weight $\widehat S_1$ will equal $S_1$ on group 1 and a
weight at least one on group 2. In particular
$\widehat S_i I_i=I_i S_i$ and $W_i I_i=I_i V_i$ for $i=1,2$.

\begin{lemma}\label{lem:double}
Given a finite $\FF\subset\PP$ and $\epsilon,\gamma>0$ we can choose
$\widehat S_1$ and a single block $C$ on $K_{2L}$ such that $C$ is
within $\epsilon$ of $U$ and
$Z_i=\rho_i\widehat S_i C\widehat S_i^{-1}$ satisfies
\begin{equation}\label{eq:newmetrics}
 \|Z_i-W_i\|<\epsilon,\quad E_{Z_i}\ge E_{W_i},\quad
 \|(Z_i-W_i)^*v\|\le\epsilon E_{Z_i}(v).
\end{equation}
All three operators $C,Z_1,Z_2$ have numerical range in
$\Sigma_{\nu_{n-1}}$ and energy equivalent to $e_b$, where $b$ is the
order of $C$. For every $p_1,p_2\in\FF$ put
\[
 P=I_1\big(p_1(A)\oplus p_2(A)\big)I_1^* .
\]
For each $r\in \mathcal K_n$ and $\lambda>0$ there is $q\in\PP$ with
\begin{equation}\label{eq:double}
 \|q(C^r)-P\|<\gamma,\qquad
 \max\{\|q(V_1^r)\|,\|q(V_2^r)\|,\|q(Z_1^r)\|\}<\lambda.
\end{equation}
\end{lemma}

\begin{proof}
The resolvent sectors for all old blocks can be taken to have
half-angles below $\xi_i/3$ in \eqref{eq:angles}. They miss a
neighborhood of the direction $\phi$ since their centers are
$\phi-\xi_i$ or $-\phi-\xi_i$. This also holds for the rotated
principal block $\zeta A$.

We first separate the two copies of $A$ from one another. Approximate
$A$ by two blocks $B_1,B_2$ with distinct phases
$-\phi+\xi$ so close to $-\phi$ that their resolvent sectors can be
made disjoint from one another and from all old sectors. Use
Lemma~\ref{lem:approx} with empty second part and $S_L=S=S_A$, the
original undoubled weight. Thus each of the unweighted, weighted and
rotated weighted approximations satisfies \eqref{eq:close}--\eqref{eq:adj}
with error less than $\epsilon/3$ and angle $\nu_{n-1}$. Require also
$\|p(B_j)-p(A)\|<\gamma/4$ for the finitely many $p\in\FF$.

Form $Y=(B_1\oplus D)\oplus(B_2\oplus D)$. By Lemma~\ref{lem:sep},
for each pair there is a polynomial $p\in\PP$ with
$\|p(Y)-P\|<\gamma/2$. Indeed prescribe $p_j(B_j)$ on the two
separated blocks and zero on the remaining intervals. Keep these
finitely many polynomials.

We now replace the entire direct sum $Y$ by one block. Fix the phase
of $C$ as in \eqref{eq:angles} and require its order
to be small enough for Lemma~\ref{lem:powers} with $V_1,V_2$
as above. Apply Lemma~\ref{lem:approx} to $Y$ with first group the $B_j$ intervals,
$S_L=S_1$ and $S=\widehat S_2$. Its three reference operators are $Y$,
the rotated weighted first group extended by zero, and the whole weighted
operator. They satisfy the numerical range assumption by the first
approximation and damping. The required form bound follows from
Lemma~\ref{lem:energy} on the finite partition. Take error below
$\epsilon/3$ and preserve the retained values within $\gamma/4$.
Denote the last two reference operators by $Y_1,Y_2$.
The first approximation gives
\[
 E_{Y_i}\ge E_{W_i},\qquad
 \|(Y_i-W_i)^*v\|\le(\epsilon/3)E_{Y_i}(v).
\]
Indeed the errors on the two $B_j$ intervals add in squared norm and
there is no error on the remaining intervals. The second approximation
gives $E_{Z_i}\ge E_{Y_i}$ and
$\|(Z_i-Y_i)^*v\|\le(\epsilon/3)E_{Z_i}(v)$.
This proves the adjoint estimate in \eqref{eq:newmetrics} by addition,
also for the degenerate form of $W_1$. The operator norm estimates
follow by the triangle inequality, and $\|p(C)-P\|<3\gamma/4$.

These choices of $C$ and $\widehat S_1$ work for all pairs and all
$r\in\mathcal K_n$. For the chosen pair and $r$, apply
Lemma~\ref{lem:powers} with error below $\min(\gamma/4,\lambda)$ to
approximate $p(C)$ by $q(C^r)$ and zero by the other three entries.
This proves \eqref{eq:double}. Since $Z_2^r$ is similar to $C^r$,
its polynomial value is determined by $q(C^r)$. We control this
value separately in Proposition~\ref{prop:step}.
\end{proof}

\section{The correction of the scalar moments}

The moment correction must preserve a prescribed functional while
changing the initial vector by as little as possible. We first record
the resolvent estimate that makes these two requirements compatible.

When $E_A$ is a norm, let $E_A^*$ denote its continuous linear
functionals. Since $E_A(v)\le\|A\|^{1/2}\|v\|$, each such functional
has a representing vector in the original Hilbert space. Write $\|y\|_{E_A^*}=\sup_{E_A(v)\le1}|\ip v y|$.
Every piecewise smooth vector of bounded variation belongs to $E_X^*$ for
admissible $X$, by Lemma~\ref{lem:energy} and \eqref{eq:equiv}.

\begin{lemma}\label{lem:dual}
Let $A$ be bounded with numerical range in $\Sigma_\nu$ for $\nu<\pi/2$, with $E_A$
a norm, and put $R_\lambda=(I+\lambda A)^{-1}$, $\lambda>0$.
As $\lambda\to\infty$, $R_\lambda\to0$ strongly and
$\|R_\lambda^*y\|_{E_A^*}\to0$ for every $y\in E_A^*$.
\end{lemma}
\begin{proof}
Accretivity of $A$ and $A^*$ gives invertibility and $\|R_\lambda\|\le1$.
Since $\ker A^*=0$, the range of $A$ is dense. Use
$R_\lambda A=(I-R_\lambda)/\lambda$ for strong convergence.
Writing $v=R_\lambda u$ gives
\[
 E_A(v)^2+\lambda\|Av\|^2=\Real\ip{Av}u
 \le (1+\tan\nu)E_A(v) E_A(u).
\]
Thus $R_\lambda$ is uniformly bounded in the energy norm, and
$\|A R_\lambda u\|\le C\lambda^{-1/2}E_A(u)$.
The range of $A^*$ is dense in $E_A^*$. Indeed, \eqref{eq:form} extends
the form $(v,h)\mapsto\ip{Av}h$ to the Hilbert completion for $E_A$.
Its Hermitian part is the inner product induced by $\Real A$. Thus
the representing operator is $I+iD$ with $D$ bounded self-adjoint. For $h$ in the original space the representative
of $v\mapsto\ip{Av}h$ in the completion is $(I-iD)h$. These vectors are
dense since $I-iD$ is invertible and the original space is dense.
Finally $\|R_\lambda^*A^*h\|_{E_A^*}\le C\lambda^{-1/2}\|h\|$ by the
second estimate. Uniform boundedness on the dual gives the claim.
\end{proof}

\begin{proposition}[One inductive step]\label{prop:step}
Let $X=A\oplus D$ be admissible at level $n-1$ on $K_L$ and let
$x,y\in K_L$ with $y$ piecewise smooth of bounded variation.
Given a finite $\FF\subset\PP$ and $h,\gamma,\delta>0$, put
\[
 H'=K_{2L}\oplus(\operatorname{dom} U_1\oplus K_{2L})
               \oplus(\operatorname{dom} U_2\oplus K_{2L}),\qquad
 Jv=2^{-1/2}(v,v)\oplus0\oplus0 .
\]
Here $\operatorname{dom} U_i$ denotes the full space of group $i$.
Identify each group with the interval obtained by concatenating its
constituent intervals in their original order, using translations.
Concatenate the five displayed components of $H'$ in the same way.
Their total length is $2L+2L+2(2L)=8L$.
There are an admissible $X'=C\oplus D'_1\oplus D'_2$ on $H'=K_{8L}$
at level $n$ and vectors $x',y'$ with $y'$ piecewise smooth of bounded
variation, such that
\begin{align}
 &\|X'-(U\oplus0\oplus0)\|<h,\qquad
 \|x'-Jx\|+\|y'-Jy\|<\delta,\label{eq:small}\\
 &\ip{(X')^{mk}x'}{y'}=\ip{X^{mk}x}y\qquad(k\ge0).\label{eq:carry}
\end{align}
For each $p_1,p_2\in\FF$ and $r\in \mathcal K_n$ there is $q\in\PP$ with
\begin{equation}\label{eq:pair}
 \|q((X')^r)-(P\oplus0\oplus0)\|<\gamma,\quad
 P=(p_1(A)\oplus0_D)\oplus(p_2(A)\oplus0_D).
\end{equation}
Here $0_D$ denotes zero on the space of $D$.
\end{proposition}

\begin{proof}
Use the doubled-interval notation. Write $a=(x,x)/\sqrt2$,
$b=(y,y)/\sqrt2$ and $a_i=I_i^*a$, $b_i=I_i^*b$. The notation $b$ here
denotes a vector. We write $S^{-*}=(S^{-1})^*$.

We first choose the weights and the operators that will correct the
moments. These choices precede the construction of the new block. Choose the damping weights so that
$\|V_i\|,\|W_i\|<h/4$ and
\begin{equation}\label{eq:damped}
 \|\widehat S_2 P\widehat S_2^{-1}\|<\gamma/8
\end{equation}
for all the prescribed pairs. This is possible since $p(0)=0$ for
$p\in\FF$ and $S_A A S_A^{-1}$ can be made arbitrarily small.
Choose $\eta>0$ such that
\[
 \eta\sum_{i=1}^2(\|S_i a_i\|+\|\widehat S_i^{-*}b\|)<\delta/2 .
\]
This choice is uniform over the still unspecified part of $\widehat S_1$,
because $\|\widehat S_1^{-*}b\|\le\|S_1^{-*}b_1\|+\|b_2\|$.

When $b_i\ne0$ choose $u_i=U_i u_i^0$ with $\ip{u_i}{b_i}=1$ by density
of the range. When $b_i=0$ put $u_i=u_i^0=0$. For $\tau>0$ set
\[
 R_i=(I+\tau U_i)^{-1},\qquad w_i=R_i^*b_i,\qquad
 K_i=I-R_i+u_i\otimes w_i,\qquad G_i=S_i K_i S_i^{-1}.
\]
The rank-one term restores the functional lost on subtracting $R_i$.
Indeed $(u_i\otimes w_i)^*b_i=\ip{b_i}{u_i}w_i=w_i$ when $b_i\ne0$,
and $w_i=0$ otherwise. Thus $K_i^*b_i=b_i$. Lemma~\ref{lem:dual} gives
$\|w_i\|_{E_{U_i}^*}\to0$ as $\tau\to\infty$, since $b_i$ belongs to
the energy dual. Thus
\[
 \|K_i a_i-a_i\|\le\|R_i a_i\|+
       \|u_i\|\,E_{U_i}(a_i)\|w_i\|_{E_{U_i}^*}\longrightarrow0 .
\]
Require $\sum_i\|K_i a_i-a_i\|<\delta/2$ and allow $\tau$ to be increased
as needed below.

The two auxiliary summands will cancel the change in the prescribed moments.
For $C,\widehat S_1,Z_i$ to be chosen by Lemma~\ref{lem:double}, put
$L_i=I_i G_i$ and
\begin{equation}\label{eq:matrix}
 D'_i=\begin{pmatrix}
 V_i&0\\ \eta^{-2}(Z_i L_i-L_i V_i)&Z_i
 \end{pmatrix},\qquad X'=C\oplus D'_1\oplus D'_2 .
\end{equation}
The operators $L_i$ are independent of the unspecified weight. The
factor $\eta^{-2}$ compensates for the two factors of $\eta$ in the
auxiliary components of the following vectors.
Define
\[
 x'=\Big(\sum_i I_i K_i a_i\Big)\oplus
       \bigoplus_i(\eta S_i a_i,0),\qquad
 y'=b\oplus\bigoplus_i(0,-\eta\widehat S_i^{-*}b).
\]
The choices of $\eta$ and $\tau$ give the claimed vector estimates.
All inverse weights preserve piecewise smoothness and bounded variation,
so $y'$ has the required regularity. For
\[
 T_i=\begin{pmatrix}I&0\\-\eta^{-2}L_i&I\end{pmatrix}
 \quad\text{we have}\quad D'_i=T_i(V_i\oplus Z_i)T_i^{-1}.
\]
For a polynomial $q$ the lower left entry of $q(D'_i)$ is therefore
$\eta^{-2}(q(Z_i)L_i-L_i q(V_i))$. The two identities
\[
 \begin{aligned}
 \widehat S_i^{-1} Z_i^j L_i S_i a_i &= \rho_i^j C^j I_i K_i a_i,\\
 \widehat S_i^{-1} L_i V_i^j S_i a_i &= \rho_i^j I_i K_i U_i^j a_i
 \end{aligned}
\]
use $\widehat S_i I_i=I_i S_i$. Pairing their difference with $-b$
and using $K_i^*b_i=b_i$ yields, for every $j\ge0$,
\begin{align}
 \ip{(X')^j x'}{y'}
 &=\sum_{i=1}^2\big[(1-\rho_i^j)\ip{C^jI_i K_i a_i}b
                  +\rho_i^j\ip{U_i^j a_i}{b_i}\big] \notag\\
 &=(1-\zeta^j)\ip{C^jI_1 K_1 a_1}b+
        \zeta^j\ip{U_1^j a_1}{b_1}+\ip{U_2^j a_2}{b_2}.
 \label{eq:identity}
\end{align}
For $j=mk$ the right-hand side is $\ip{U^j a}b=\ip{X^j x}y$.
This gives \eqref{eq:carry} without rotating group 2.

We must also keep the corrections small despite the factor
$\eta^{-2}$ in \eqref{eq:matrix}. We show that for any $\rho>0$
we can arrange
\begin{equation}\label{eq:off}
 |\ip{(Z_i L_i-L_i V_i)f}g|\le\rho E_{V_i}(f)E_{Z_i}(g).
\end{equation}
We first enlarge $\tau$, then make $\epsilon$ in
Lemma~\ref{lem:double} small. By construction
\[
 E_{V_i}(I_i^*g)\le E_{W_i}(g)\le E_{Z_i}(g).
\]
The norms $E_{V_i}(S_i f)$ and $E_{U_i}(f)$ are equivalent by damping,
\eqref{eq:equiv} and the multiplier bounds on each interval for $S_i$
and $S_i^{-1}$. Thus for $w_i'=S_i^{-*}w_i$ we have
\[
 \|w_i'\|_{E_{V_i}^*}
 =\sup_{E_{V_i}(S_i f)\le1}|\ip f{w_i}|
 \le C\|w_i\|_{E_{U_i}^*}\longrightarrow0 .
\]

Write $G_i=G_i^0+u_i'\otimes w_i'$ with $u_i'=S_i u_i$ and
$G_i^0=S_i(I-R_i)S_i^{-1}$. The latter commutes with $V_i$.
For fixed $\tau$, $\|G_i^0 f\|\le C_\tau E_{V_i}(f)$, since
$G_i^0=\tau\rho_i^{-1}S_iR_i S_i^{-1}V_i$ and
$\|V_i f\|\le C E_{V_i}(f)$ by \eqref{eq:form}. Since $W_iI_i=I_iV_i$ and $G_i^0$ commutes with $V_i$, the
contribution of $G_i^0$ to the difference in \eqref{eq:off} is
$(Z_i-W_i)I_iG_i^0$. The adjoint estimate in \eqref{eq:newmetrics}
therefore gives
\[
 |\ip{(Z_i-W_i)I_iG_i^0 f}g|
 \le\epsilon C_\tau E_{V_i}(f)E_{Z_i}(g).
\]
For the rank-one part the two terms are
$(Z_i I_i u_i')\otimes w_i'$ and $-(I_i u_i')\otimes V_i^*w_i'$.
For $\epsilon<1$ we have $\|Z_i\|\le 1+\|W_i\|$. Hence
\[
 |\ip{Z_i I_i u_i'}g|
 \le(1+\tan\nu_{n-1})(1+\|W_i\|)^{1/2}\|u_i'\| E_{Z_i}(g).
\]
Also $u_i'=\rho_i^{-1} V_i S_i u_i^0$, giving
$|\ip{I_i u_i'}g|\le C E_{V_i}(I_i^*g)\le C E_{Z_i}(g)$.
Finally $|\ip{V_i f}{w_i'}|\le\|w_i'\|_{E_{V_i}^*}E_{V_i}(V_i f)
\le C\|w_i'\|_{E_{V_i}^*} E_{V_i}(f)$, since
$E_{V_i}(V_i f)\le\|V_i\|^{1/2}\|V_i f\|$.
The coefficient in \eqref{eq:off} can thus be taken to be
$C_*\|w_i'\|_{E_{V_i}^*}+\epsilon C_\tau$. Here $C_*$ is independent of $\tau$
and both constants are independent of the new block $C$ and of
the unspecified part of $\widehat S_1$.

Choose $\eta^{-2}\rho$ smaller than
\[
 \min\big\{1,\sin(\nu_n-\nu_{n-1}), h/(4(1+\max_i\|W_i\|))\big\}.
\]
For $\epsilon<\min(1,h/4)$ the norm of the lower left entry is at
most $\eta^{-2}\rho\sqrt{\|V_i\|\|Z_i\|}<h/4$, since $V_i$ is a
compression of $W_i$ and $\|Z_i\|\le1+\|W_i\|$.
Its contribution to each defining half-plane form is at most
$\eta^{-2}\rho(E_{V_i}(f)^2+E_{Z_i}(g)^2)/2$.
Hence $W(D'_i)\subset\Sigma_{\nu_n}$,
$E_{D'_i}(f,g)^2\asymp E_{V_i}(f)^2+E_{Z_i}(g)^2$ and $\|D'_i\|<h$.
This proves the operator estimate in \eqref{eq:small}.

We turn to the polynomial approximation in \eqref{eq:pair}. The
power calculus respects similarities and direct sums by the
Balakrishnan formula. The lower left entry of $q((D_i')^r)$ is therefore
$\eta^{-2}(q(Z_i^r)L_i-L_i q(V_i^r))$. Lemma~\ref{lem:double} gives
arbitrarily small values on $V_1^r,V_2^r,Z_1^r$. For the remaining entry
$Z_2^r=\widehat S_2 C^r\widehat S_2^{-1}$ put
$M=\|\widehat S_2\|\|\widehat S_2^{-1}\|$, which is already fixed.
Take $\gamma'$ as the tolerance in Lemma~\ref{lem:double}. For
$E=q(C^r)-P$ the full identity reads
\[
 q(Z_2^r)L_2=\widehat S_2 E\widehat S_2^{-1} L_2 ,
\]
because $P\widehat S_2^{-1}L_2=P I_2 S_2^{-1}G_2=0$.
Thus, by \eqref{eq:damped},
\[
 \|q(Z_2^r)\|\le\gamma/8+M\gamma',\qquad
 \|q(Z_2^r)L_2\|\le M\gamma'\|L_2\|.
\]
In particular the fixed error $\gamma/8$ is never multiplied by
$\eta^{-2}$. The two off-diagonal norms for $q((D'_i)^r)$ are bounded,
respectively, by
\[
 2\eta^{-2}\lambda\|L_1\|,\qquad
 \eta^{-2}(M\gamma'+\lambda)\|L_2\|.
\]
Choose $\gamma'<\gamma$ and then $\lambda$ sufficiently small that
both bounds are below $\gamma/4$, $M\gamma'<\gamma/8$ and
$\lambda<\gamma/4$. Each auxiliary matrix has norm below $\gamma/2$
after applying $q$ to its $r$th power, by adding the maximum diagonal
norm to the off-diagonal norm.

We summarize the dependence of the parameters, since the same
operator must work for the whole compact set of exponents.
Fix the damping weights, $u_i$ and $\eta$ first. Choose
$\rho$ as above, then $\tau$ large enough for the vector estimates and
$C_*\|w_i'\|_{E_{V_i}^*}<\rho/2$. Choose $\epsilon$ with
$\epsilon C_\tau<\rho/2$ and $\epsilon<\min(1,h/4)$. Now $L_i$ and $M$
are fixed, so the indicated choices of $\gamma'$ and $\lambda$ are
possible. Apply Lemma~\ref{lem:double} once with $\epsilon,\gamma'$.
This fixes the new block and the remaining weight simultaneously for all
pairs and all $r\in\mathcal K_n$. Only the polynomial is subsequently
selected for the individual pair and exponent. This proves \eqref{eq:pair}.

Finally the diagonal entries of $V_1$ are rotated copies of the old
principal block. Those of $V_2$ keep their old phases. The new entries
$Z_1,Z_2$ are weighted copies of $\zeta C,C$. Each diagonal entry thus has one of the two permitted phases,
and no previously rotated block is rotated a second time. The triangular shears and the inherited
similarities give similarity to the direct sum of diagonal entries.
The first summand $C$ is a single block, so $X'$ is admissible.
\end{proof}

\section{The limit and transitivity}\label{sec:limit}

The auxiliary summands in \eqref{eq:matrix} require a modification
of the embeddings in \cite[\S\S6--7]{KL}. At each stage the old
vectors are embedded diagonally in two copies of the old space.
Operators act on both copies and vanish on the auxiliary summands.
This distinction allows us to control scalar moments along the diagonal
while prescribing polynomial actions on the two copies independently.

\begin{proof}[Proof of Theorem~\ref{th:m}]

Start on $H_0=K_2$ with $X_0=C_0\oplus D_0$ consisting of two copies
of $e^{i\theta}J^b$ on unit intervals, with parameters as in
\eqref{eq:angles}. This is admissible by \eqref{eq:four}.
Take unit $C_c^\infty$ vectors $x_0,y_0$ supported respectively in
$(2/3,1)$ and $(0,1/3)$. Every moment of this pair vanishes by causality.
At step $n\ge1$ use Proposition~\ref{prop:step} to form $X_n$ on
$H_n=K_{2\cdot8^n}$ from $X_{n-1}$ on $H_{n-1}$. Denote the isometry there by
$J_n$, and identify the spaces by these isometries. The completion of the
increasing union is denoted by $\HH$, and $P_n$ is the orthogonal projection
onto $H_n$. Lift operators by the nonunital isometric $*$-homomorphisms
\[
 B\longmapsto B\oplus B\oplus0\oplus0
\]
in the decomposition of Proposition~\ref{prop:step}. These lifts intertwine
$J_n$ for both $B$ and $B^*$, so that $J_n H_{n-1}$ reduces the lift.
For any $B$ on $H_j$, its successive lifts define compatible operators
on the increasing union with common norm $\|B\|$. They extend uniquely to
$\wh B$ on $\HH$, and the same holds for the adjoints. This defines an
isometric $*$-homomorphism with $H_j$ reducing $\wh B$ and
$p(\wh B)=\wh{p(B)}$ for $p\in\PP$. In particular \eqref{eq:small} gives
$\|\wh X_n-\wh X_{n-1}\|<h_n$, with $h_n$ chosen below.

Let $F_n$ be the finite-dimensional subspace of step functions on the
grid of mesh $2^{-n}$ in $H_n$, and $E_n$ its orthogonal projection.
The spaces $F_n$ are increasing under the embeddings and have dense
union in $\HH$. Indeed the endpoints of the copies are integers, so the dyadic grids
are compatible. A vector in a fixed $H_j$ can be approximated by step
functions on finer grids in that space. Copying the approximants into
$H_n$ preserves the total squared error.

We will use the projections $E_n$ to test transitivity with finitely
many polynomials at each stage. For $n\ge1$, after constructing $X_n=C_n\oplus D_n$,
where $D_n$ denotes the sum of the two auxiliary matrices, write
$v_-,v_+$ for the two $H_{n-1}$ components of $v\in H_n$ in the
summand on which $C_n$ acts. For $p\in\PP$ put
\[
 B_n(p)=p(C_n)\oplus0_{D_n}.
\]
It need not equal $p(X_n)$. The next induction step will realize
two such operators, to a prescribed tolerance, by a single polynomial.
There is a finite set $\mathcal U_n\subset\PP$ with
$\|B_n(p)\|\le1$ for $p\in\mathcal U_n$ and a number $0<\mu_n\le1$
such that
\begin{equation}\label{eq:test}
 \max_{p\in\mathcal U_n}\Real\ip{B_n(p)v}w\ge\mu_n
\end{equation}
whenever $\|v\|,\|w\|\le2$ and
$\|E_{n-1}v_-\|,\|E_{n-1}w_+\|\ge1/4$.
The conditions imply $v_-\ne0$ and $w_+\ne0$. In the principal
interval the essential left endpoint of the support of $v$ is therefore
strictly before the midpoint, and the essential right endpoint for $w$
is strictly after it. By \eqref{eq:end} some power of $C_n$ detects them.
Normalize the corresponding monomial and adjust its phase to obtain a
strictly positive real pairing. The test set of pairs is weakly compact
since the two projections are finite rank. Each $B_n(p)$ is compact
since $p(0)=0$, so the pairing is jointly weakly continuous on this
bounded set. Take a finite subcover of the sets of strict positivity,
then minimize the maximum of the associated real parts. This gives
\eqref{eq:test}.

To preserve positivity in \eqref{eq:test} through the later
approximations, we choose each tolerance in terms of the preceding
lower bounds.
Start with $\FF_0=\{0\}$ and $r_0=1$. At stage $n$ take
\[
 \gamma_n=2^{-n-4}\min\big(\{1\}\cup\{\mu_j:1\le j<n\}\big),
 \qquad h_n=r_{n-1}/2,\qquad \delta_n=2^{-n-3}.
\]
Apply Proposition~\ref{prop:step} with $\FF_{n-1}\cup\{p_*\}$,
$p_*(z)=z$. For $r=1$ retain from \eqref{eq:pair} one polynomial for
every ordered pair in $\FF_{n-1}^2$. Let $\FF_n$ consist of these,
$\mathcal U_n$ and zero. Then
\[
 \max_{p\in\FF_n}\|B_n(p)\|\le1+\sum_{j\le n}\gamma_j<2 .
\]
Indeed, at the first level the only previous pair is $(0,0)$.
At each level every polynomial $q$ retained for a pair from
$\FF_{n-1}^2$ has $\|q(X_n)\|\le1+\sum_{j\le n}\gamma_j$ by induction.
Replacing $q(X_n)$ by $B_n(q)$ cannot increase the norm or the error
in \eqref{eq:pair} because the target vanishes on $D_n$. For a new test
$p\in\mathcal U_n$ there is only a bound on $B_n(p)$ at this step.
The pair $(p_*,p_*)$ serves a separate purpose, described below.
Since $X_n$ is quasinilpotent, choose $k_n\ge2$ so that
$\|X_n^{k_n}\|<2^{-nk_n}$. Choose $0<r_n<r_{n-1}/2$ sufficiently
small that $\|B-\wh X_n\|\le r_n$ implies
\begin{equation}\label{eq:ball}
 \|B^{k_n}\|<2^{-nk_n},\qquad
 \max_{p\in\FF_n}\|p(B)-p(\wh X_n)\|<2^{-n}.
\end{equation}
This is independent of future choices of the ambient space. The polynomial
bounds follow by telescoping the powers, using only $\|X_n\|$ and the
coefficients in a finite list.

The pair $(p_*,p_*)$ allows us to recover the limit operator
from each of its nonexceptional powers.
Indeed, \eqref{eq:pair} and \eqref{eq:small} give, for each
$r\in\mathcal K_n$, a polynomial $q\in\PP$ with
\begin{equation}\label{eq:profile}
 \|q(X_n^r)-X_n\|<e_n,\qquad
 e_n=\gamma_n+h_n+\|D_{n-1}\|.
\end{equation}
Here $\gamma_n$ bounds the polynomial approximation error, $h_n$
bounds the change from the lifted operator, and $\|D_{n-1}\|$ is the
cost of replacing both copies of $D_{n-1}$ by zero.
By \eqref{eq:small}, $\|D_j\|<h_j$ for $j\ge1$, hence $e_n\to0$.
These extra polynomials are separate from $\FF_n$.

The estimate lifts to $\wh X_n$ with the same norm. For a nonunital
lift $\Phi$, put $P=\Phi(I)$. Then
\[
 (tI+\Phi(B))^{-1}=t^{-1}(I-P)+\Phi((tI+B)^{-1}),
\]
so positive powers commute with the lift by Balakrishnan's formula.
For accretive $B$ in a fixed norm ball, the map $(B,r)\mapsto B^r$
is uniformly continuous in norm for $1/n\le r\le n$, independently of
the ambient space. To see this, write
$B^r=(B^{r/(n+1)})^{n+1}$. In the integral for the inner power the
exponents stay in a compact subinterval of $(0,1)$. The bound
$\|B(tI+B)^{-1}\|\le\min(2,\|B\|/t)$ controls the two tails uniformly.
On compact intervals of $t>0$ use the resolvent identity and
$\|(tI+B)^{-1}\|\le1/t$.

By continuity the strict bounds in \eqref{eq:profile} hold on relative
neighborhoods of their respective exponents. On $H_n$ choose a
finite family $\mathcal Q_n$ of polynomials whose neighborhoods cover
$\mathcal K_n$. The isometric lift preserves each approximation error.
Thus for every $r\in\mathcal K_n$,
$\min_{q\in\mathcal Q_n}\|q(\wh X_n^r)-\wh X_n\|<e_n$.
The uniform continuity just proved allows $r_n$ to be decreased so that
for all accretive $B$ within $r_n$ of $\wh X_n$,
\[
 \sup_{r\in\mathcal K_n}\ \max_{q\in\mathcal Q_n}
 \|(q(B^r)-B)-(q(\wh X_n^r)-\wh X_n)\|<e_n .
\]
Consequently $\sup_{r\in\mathcal K_n}\min_{q\in\mathcal Q_n}
\|q(B^r)-B\|\le 2e_n$. This choice uses only stage $n$ data.

The norm limit $A=\lim_n\wh X_n$ exists, with
$\|A-\wh X_n\|\le\frac12\sum_{j\ge n}r_j\le r_n$.
By \eqref{eq:ball}, $r_{\rm sp}(A)\le\|A^{k_n}\|^{1/k_n}<2^{-n}$
for every $n$.
Also $W(A)\subset\Sigma_\omega$ by the corresponding inclusion for
each lift. The vectors $x_n,y_n$ converge in the identified spaces to
vectors $x,y$ at distance at most $\sum_{n\ge1}\delta_n=1/8$ from their
initial unit vectors. Thus they are nonzero. By \eqref{eq:carry} and norm
convergence, $\ip{A^{mk}x}y=0$ for every fixed $k\ge0$.
For every $r>0$ outside $m\N$, we have $r\in \mathcal K_n$ for all sufficiently
large $n$. As $A$ is accretive, the additional bounds give
$A\in\mathcal A(A^r)$. The reverse inclusion follows from the
Balakrishnan formula in Section~\ref{sec:reduction}. The same limit
operator therefore works for all the stated exponents.

Transitivity follows from the finite tests in \eqref{eq:test}.
Take arbitrary unit vectors $u,v\in\HH$. Fix $n\ge1$ and $a,b\in F_{n-1}$
such that $\|u-a\|,\|v-b\|<1/8$. For $N>n$, following the first
two copies at each step gives $M=2^{N-n}$ orthogonal copies of $H_n$
in $H_N$, with a possible orthogonal remainder. On these copies the
components of $P_Nu,P_Nv$ have the form $M^{-1/2}u_j,M^{-1/2}v_j$, respectively.
Writing $\tilde a=J_na$, $\tilde b=J_nb$, we have
\[
 \frac1M\sum_j\|u_j-\tilde a\|^2<1/64,\qquad
 \frac1M\sum_j\|v_j-\tilde b\|^2<1/64 .
\]
These inequalities follow by projecting the two errors onto the
selected copies. In each inequality the fraction of indices with
error at least $1/4$ is strictly less than $(1/64)/(1/4)^2=1/4$. Hence for more than half the indices both errors in norm
are below $1/4$.
At each such index the two norms are below $2$ and both required
projections have norm at least $7/(8\sqrt2)-1/4>1/4$.
Choose $p_j\in\mathcal U_n$ by \eqref{eq:test} there and zero elsewhere.
The operator $B_N$ acting by $B_n(p_j)$ on these copies and by zero on
the remainder satisfies
\[
 \|B_N\|\le1,\qquad
 \Real\ip{B_N P_Nu}{P_Nv}\ge\mu_n/2 .
\]

Combine successive pairs of polynomials using \eqref{eq:pair} at $r=1$.
For each pair the error relative to its two target operators is at most
$\gamma_j$ plus the larger of their two previously accumulated errors.
At intermediate levels $j$ use $B_j(q)$ in place of $q(X_j)$ for the
newly retained $q$. This discards a summand with target zero. At the
last step use $q_N(X_N)$ itself. Since $N>n$, $q_N$ comes from a
retained pair, hence $\|q_N(X_N)\|<2$ for the whole operator. We have
$q_N\in\FF_N$ and
\[
 \|q_N(X_N)-B_N\|\le\sum_{j=n+1}^{N}\gamma_j\le\mu_n/16 .
\]
On $H_N$ the real pairing is thus at least
$\mu_n/2-\mu_n/16=7\mu_n/16$. Since $H_N$ reduces $q_N(\wh X_N)$,
there are no mixed terms between $H_N$ and $H_N^\perp$. The norm
bound on $q_N(\wh X_N)$ and \eqref{eq:ball} now give
\[
 \Real\ip{q_N(A)u}v
 \ge \frac{7\mu_n}{16}
    -2\|(I-P_N)u\|\|(I-P_N)v\|-2^{-N}.
\]
For fixed $n$ this is strictly positive when $N$ is large enough.
No proper nonzero closed invariant subspace can exist, since one could
choose $u$ in it and $v$ in its orthogonal complement. This proves
transitivity. In particular $A\ne0$. Set $Q=A/\|A\|$. Positive rescaling preserves the vanishing moments
and the asserted algebra equalities.
\end{proof}

\section{The critical angle for quasinilpotents}\label{sec:critical}

The distinction between invertible and quasinilpotent operators
is particularly sharp at the angle $\pi/\alpha$. Fix $\alpha>1$
and take the semigroup $S(t)=e^{tG}$ of \cite[Theorem~E]{KL}
with $\tau=\alpha$. Since $\sigma(G)=i[-\pi/\alpha,\pi/\alpha]$
lies in the strip $|\Imag z|<\pi$, the principal branch satisfies
$(e^z)^s=e^{sz}$ on a neighbourhood of $\sigma(G)$. The holomorphic
functional calculus therefore gives
\[
 B=S(1),\qquad B^s=S(s)\quad(s>0).
\]
The operator $B$ is invertible. Its spectrum is the arc
$\{e^{it}:|t|\le\pi/\alpha\}$, so $\omega(B)=\pi/\alpha$ by the
resolvent bounds near zero and infinity. Thus \cite[Theorem~E]{KL}
gives precisely the interval $[\alpha,\infty)$ of exceptional exponents
described in the introduction. By \cite[Theorem~F]{KL}, the powers
with exponents in a nonempty set $\Lambda\subset(0,\infty)$ share
a nontrivial closed invariant subspace exactly when the additive
subgroup generated by $\Lambda$ is $d\mathbb Z$ for some $d\ge\alpha$.

In particular, $B^\alpha$ and $B^{3\alpha/2}$ each have nontrivial
closed invariant subspaces, but none in common. Their exponents
generate $(\alpha/2)\mathbb Z$, whose smallest positive element
lies below $\alpha$. For the operator in Theorem~\ref{th:main},
all exceptional exponents belong to the single group
$\alpha\mathbb Z$ and all the corresponding powers share a nontrivial
closed invariant subspace.

For a quasinilpotent operator at the critical angle there are two
questions. Can we still recover the operator by polynomial approximation
from its $\alpha$th power? If recovery fails, can the operator itself
be transitive while its $\alpha$th power is not? We give a sufficient
condition for recovery and determine how far it extends in a scale
of resolvent bounds. The second question remains open.

Fix $\alpha>1$, put $\theta=\pi/\alpha$ and choose
$0<\delta_0<\min\{\pi-\theta,\pi/2\}$. For a bounded quasinilpotent
$B$ define
\begin{equation}\label{eq:angular}
 M_B(\delta)=
 \sup_{\substack{\lambda\ne0\\|\arg\lambda|\ge\theta+\delta}}
       \|\lambda(\lambda I-B)^{-1}\|,\qquad 0<\delta\le\delta_0 .
\end{equation}
When $\omega(B)\le\theta$, these numbers are finite. The issue
is how fast they grow as the two rays approach the sector.

\begin{proposition}\label{prop:endpoint}
Let $B$ be a bounded sectorial quasinilpotent with $\omega(B)\le\theta$.
If
\begin{equation}\label{eq:loglog}
 \int_0^{\delta_0}\log\bigl(1+\log(1+M_B(\delta))\bigr)\,d\delta<\infty ,
\end{equation}
then $\mathcal A(B^\alpha)=\mathcal A(B)$ and
$\Lat(B^\alpha)=\Lat(B)$. In particular, for each $\alpha>1$ these
equalities hold whenever $W(B)\subseteq\Sigma_{\pi/\alpha}$.
\end{proposition}

The double logarithm in \eqref{eq:loglog} also occurs in Levinson's
theorem on families of holomorphic functions, recalled in
\cite[p.~889]{Log}. We use the lower Legendre transform appearing
in the work of Matsaev and Sodin \cite[\S2.3, (2.8)--(2.9)]{MS}
and give the estimates needed here for a monotone majorant.
The uniqueness argument is of Carlson type. In the classical theorem
the exponential type on the imaginary axis is strictly less than
$\pi$ \cite[p.~2107]{Pila}. Here the critical angle gives exactly
the factor $e^{\pi|y|}$. Quasinilpotence supplies additional decay
in the real direction.

\begin{proof}
Let $\ell\in\mathcal B(H)^*$ vanish on $\mathcal A(B^\alpha)$.
By \cite[Theorem~10.1 and p.~176]{H}, the powers $B^s$ are holomorphic
in operator norm on $\Real s>0$. Thus $F(z)=\ell(B^{\alpha z})$ is
holomorphic for $\Real z>0$. The product law gives
$F(n)=\ell((B^\alpha)^n)=0$ for every $n\in\N$.

Fix $R>0$ and $\gamma=\theta+\delta$. Let $\Gamma$ run outwards from
zero to radius $R$ at angle $-\gamma$, along the circular arc through
the positive axis to angle $\gamma$, and back to zero along the upper
ray. With the principal branch we have
\begin{equation}\label{eq:contour}
 B^s=\frac{1}{2\pi i}\int_\Gamma
       \lambda^s(\lambda I-B)^{-1}\,d\lambda,\qquad \Real s>0.
\end{equation}
The freedom to take $R$ arbitrarily small will be essential.
To justify \eqref{eq:contour}, first take $s>0$ real and replace $B$ by
$B_\varepsilon=B+\varepsilon I$, where $0<\varepsilon<\min(1,R)$.
Its spectrum is $\{\varepsilon\}$. Apply the holomorphic calculus on
the truncated sector with inner radius less than $\varepsilon$.
For fixed $\varepsilon$ the integral over the inner arc tends to zero
with its radius. On the two rays,
\[
 |\arg(\lambda-\varepsilon)|\ge\gamma,\qquad
 |\lambda-\varepsilon|\ge|\lambda|\sin\gamma .
\]
Thus $M_B(\delta)|\lambda|^{s-1}/\sin\gamma$ dominates the integrand
in norm. The resolvents converge uniformly on the outer arc.
Moreover,
\[
 t(tI+B_\varepsilon)^{-1}
 =\frac{t}{t+\varepsilon}(t+\varepsilon)((t+\varepsilon)I+B)^{-1}
\]
is uniformly bounded for $t>0$. Since the $B_\varepsilon$ are
uniformly bounded, $\|B_\varepsilon(tI+B_\varepsilon)^{-1}\|
\le C\min(1,t^{-1})$. The Balakrishnan integral therefore gives
$B_\varepsilon^s\to B^s$ in norm for $0<s<1$. Integer multiplication
gives convergence for every real $s>0$. This proves \eqref{eq:contour}
for real $s>0$. The ray integrals converge locally uniformly for
$\Real s>0$, so holomorphy gives the full identity.

Write $z=x+iy$, $g(\delta)=\log(1+M_B(\delta))$ and
$K_R=\max_{|\lambda|=R}\|\lambda(\lambda I-B)^{-1}\|$.
Since $\sigma(B)=\{0\}$, $K_R$ is finite for every $R>0$.
With $s=\alpha z$, each ray contributes the radial factor
$R^{\alpha x}/(\alpha x)$ and the arc has length at most $2\pi R$.
For $x\ge1/2$ it follows that
\[
 |F(z)|\le \|\ell\| R^{\alpha x}
 \left(K_R+\frac{M_B(\delta)}{\pi\alpha x}\right)
 e^{\pi|y|+\alpha\delta|y|}.
\]
Taking the infimum over $\delta$ gives
\begin{equation}\label{eq:envelope}
 |F(z)|\le C_R R^{\alpha x}e^{\pi|y|+m(|y|)},\qquad
 m(t)=\inf_{0<\delta\le\delta_0}\{g(\delta)+\alpha\delta t\},
\end{equation}
where $C_R$ is independent of $x,y$ and $\delta$.

We next show that this nonnegative, nondecreasing function satisfies
\begin{equation}\label{eq:weight}
 \int_0^\infty \frac{m(t)}{1+t^2}\,d t<\infty .
\end{equation}
Indeed, let $d(u)$ be the length of $\{\delta\in(0,\delta_0]:g(\delta)>u\}$.
The function $g$ is nonincreasing. For $t\ge t_0=\max\{1,g(\delta_0)^2\}$ the
set where $g(\delta)\le\sqrt t$ is nonempty and has infimum $d(\sqrt t)$.
Approaching this infimum gives $m(t)\le\sqrt t+\alpha t\,d(\sqrt t)$.
By Tonelli's theorem, with $\log_+ v=\max\{0,\log v\}$,
\[
 \int_{t_0}^\infty d(\sqrt t)\,\frac{dt}{t}
     =2\int_0^{\delta_0}\log_+\!\left(\frac{g(\delta)}{\sqrt{t_0}}\right)\,d\delta
     <\infty
\]
by \eqref{eq:loglog}. This proves \eqref{eq:weight}, since $m$ is locally bounded.

To absorb the remaining growth, define
\[
 \Phi(z)=\frac{2z}{\pi}\int_0^\infty \frac{m(t)}{z^2+t^2}\,d t,\qquad \Real z>0 .
\]
On each compact subset $K$ of the right half-plane,
$|2z/(z^2+t^2)|\le C_K/(1+t^2)$. Thus $\Phi$ is holomorphic by
\eqref{eq:weight}. Splitting $2z/(z^2+t^2)$ into $(z-it)^{-1}+(z+it)^{-1}$
inside the real part yields
\[
 \Real\Phi(x+iy)=\frac1\pi\int_{\mathbb R}
      \frac{x\,m(|t|)}{x^2+(y-t)^2}\,d t\ \ge\ \tfrac12 m(|y|).
\]
For $y\ge0$ the half-line $[y,\infty)$ has Poisson mass $1/2$ and
$m(|t|)\ge m(|y|)$ there. For $y<0$ use $(-\infty,y]$.

The function $h(z)=e^{-2\Phi(z)}F(z)/\sin(\pi z)$ is holomorphic after
removing the singularities at positive integers. For every $R>0$,
\[
 |h(x+iy)|\le C'_R R^{\alpha x}\qquad (x\ge1/2).
\]
Outside the disks $|z-n|<1/4$, $n\ge1$, this follows from the estimate
on $F$ in \eqref{eq:envelope} and the positive lower bound for
$|\sin(\pi z)|e^{-\pi|y|}$ there, since
$|\sin(\pi z)|^2=\sin^2(\pi x)+\sinh^2(\pi y)$. Inside each disk apply the maximum principle to
$R^{-\alpha z}h(z)$.

For $a>0$, the choice $R=e^{-a/\alpha}$ makes $e^{a(z-1/2)}h(z)$ bounded on
$x\ge1/2$. The half-plane maximum principle bounds its modulus by
$\sup_y|h(1/2+iy)|$, finite by the estimate with $R=1$ and independent of $a$.
One can first divide by $1+\varepsilon(z-1/2)$ and use expanding half-disks,
then let $\varepsilon\downarrow0$. Sending $a$ to infinity gives $h=0$ on $x>1/2$.
By the identity theorem $F=0$ throughout $x>0$, so $\ell(B)=F(1/\alpha)=0$.
Hahn--Banach gives $B\in\mathcal A(B^\alpha)$. Conversely, $B^\alpha\in\mathcal A(B)$ by Section~\ref{sec:reduction}.
Thus both algebras, and hence their invariant subspace lattices, coincide.

Finally, if $W(B)\subseteq\Sigma_\theta$ and
$|\arg\lambda|\ge\theta+\delta$, then for every unit vector $v$,
\[
 \|(\lambda I-B)v\|\ge|\lambda-\ip{Bv}v|
 \ge\operatorname{dist}(\lambda,\Sigma_\theta)\ge|\lambda|\sin\delta.
\]
The last inequality follows by taking the distance to each ray separately,
also when $\theta>\pi/2$. Since every $\lambda\ne0$ lies in the resolvent
set, $M_B(\delta)\le1/\sin\delta$, which implies \eqref{eq:loglog}.
\end{proof}

In particular, an accretive quasinilpotent cannot give a counterexample
for the square. More generally, \eqref{eq:loglog} holds if
$M_B(\delta)\le\exp(C\delta^{-p})$ for any fixed $p>0$. It even holds
under the bound
\begin{equation}\label{eq:scale}
 M_B(\delta)\le\exp\!\bigl(\exp(C\delta^{-p})\bigr)
 \quad\text{for all sufficiently small }\delta>0
\end{equation}
when $0<p<1$, since the integrand is then $O(1+\delta^{-p})$.

The distinction between a polynomial bound and \eqref{eq:loglog}
already occurs for compact operators. We first construct a compact
quasinilpotent $B$ with $\omega(B)=\theta$ and
\[
 \exp(c/\delta)\le M_B(\delta)\le\exp(C/\delta)
 \qquad(0<\delta\ \text{small})
\]
for some $0<c<C$. On $L^2(0,1)$ set
$A_b=e^{i(\theta-\pi b/2)}J^b$ with $0<b<\min(1/4,\theta/\pi)$.
By \eqref{eq:four}, $W(A_b)\subseteq\Sigma_\theta$. Also $A_b\to e^{i\theta}I$
strongly as $b\downarrow0$. Indeed, $J^b$ converges to the identity on
monomials by the beta integral, and $\|J^b\|\le1/\Gamma(1+b)$.
Let $N_n$ be the $n$ by $n$ matrix with ones on the first superdiagonal
and zeros elsewhere. For orders $b_n$ to be chosen, put
\[
 B=\bigoplus_{n\ge n_0}2^{-n}(I_n+N_n/n)\otimes A_{b_n}.
\]
Each summand is compact and quasinilpotent by triangularity and the
properties of $J^b$. Their norms tend to zero, so the sum is compact
and has no nonzero eigenvalues.

For $\mu=2^n\lambda$ and $R_b(\mu)=\mu(\mu I-A_b)^{-1}$, the $n$th
block of the normalized resolvent is
\[
 \sum_{k=0}^{n-1}(N_n/n)^k\otimes
       (R_{b_n}(\mu)-I)^k R_{b_n}(\mu).
\]
In the region of \eqref{eq:angular}, $\|R_b(\mu)\|\le1/\sin\delta$.
Since $n^{-k}\le1/k!$ for $k<n$, the sum has norm at most
$(\sin\delta)^{-1}\exp(1+1/\sin\delta)$.

Take $\delta_n=1/(4n)$ and $\mu_n=e^{i(\theta+\delta_n)}$, with
$n_0\ge2$ large enough that $\delta_n<\delta_0$. For each fixed $n$
the resolvent identity and the preceding uniform bound give
$R_b(\mu_n)\to(1-e^{-i\delta_n})^{-1}I$ strongly as $b\downarrow0$.
At $\lambda=2^{-n}\mu_n$ the top right entry of the block therefore
converges strongly, as $b_n\downarrow0$, to a scalar times $I$ of modulus
\[
 n^{1-n}|1-e^{-i\delta_n}|^{-n}\ge n4^n.
\]
Choose $b_n$ so that this entry has norm at least $n4^n/2$.
For small $\delta$ take $n=\lfloor1/(4\delta)\rfloor$. Then
$\delta\le\delta_n$ and $M_B(\delta)\ge n4^n/2$. This proves the
claimed bounds and forces $\omega(B)=\theta$.

We next show that the restriction $p<1$ in \eqref{eq:scale} is sharp
for recovery. For every $C>0$ there is a compact quasinilpotent $B$
of angle $\theta$ satisfying \eqref{eq:scale} with $p=1$ for which
\begin{equation}\label{eq:strict}
 \Lat(B)\subsetneq\Lat(B^\alpha),\qquad
 \mathcal A(B^\alpha)\subsetneq\mathcal A(B).
\end{equation}
To construct it, we return to the two rotations in
Section~\ref{sec:blocks}. This time we need an operator of angle zero.

For $\kappa>0$ put
\[
 S_\kappa=\frac1{\Gamma(\kappa)}\int_0^\infty u^{\kappa-1}J^u\,du
 \quad\text{on }L^2(0,1).
\]
For $\kappa=1$ this is the $L^2$ version of Lyubich's $-V_0$
\cite[(25)]{Lyu}.
See also Dungey \cite[Corollary~2.2]{Du} for integrals of powers of
sectorial operators. The norm bound for $J^u$ gives convergence at
both endpoints. On compact subintervals of $(0,\infty)$ the kernels
depend continuously on $u$ in $L^1(0,1)$. Thus $S_\kappa$ is compact,
and it is nonzero by positivity of its kernel
\[
 k_\kappa(t)=\frac1{\Gamma(\kappa)}\int_0^\infty
            \frac{u^{\kappa-1}t^{u-1}}{\Gamma(u)}\,du,\qquad t>0.
\]
For $\Real z>1$, two applications of the gamma integral give
\begin{equation}\label{eq:laplace}
 \int_0^\infty e^{-zt}k_\kappa(t)\,dt=(\log z)^{-\kappa}.
\end{equation}
Absolute convergence follows by the same calculation at $\Real z$.
Equivalently, the primitive of $k_\kappa$ vanishing at zero is the
Volterra function $\mu(t,\kappa-1,0)$ of Garrappa and Mainardi
\cite[\S\S1--2]{GM}.

For $q>1$ let $D_q$ multiply by $e^{-qt}$. By \eqref{eq:laplace},
$D_qS_\kappa D_q^{-1}$ is the compression to $(0,1)$ of the Fourier
multiplier with symbol $(\log(q+i\xi))^{-\kappa}$. Its norm is at
most $(\log q)^{-\kappa}$, and the absolute arguments of the symbol
are at most $\kappa\pi/(2\log q)$. For large $q$ this last bound
is below $\pi/2$, so it also bounds the numerical angle by Plancherel.
Letting $q$ increase proves that $S_\kappa$ is quasinilpotent and
$\omega(S_\kappa)=0$.

Now set
\[
 B=e^{i\theta}S_\kappa\oplus e^{-i\theta}S_\kappa .
\]
Then $\omega(B)\le\theta$ and the rotation formula of
Section~\ref{sec:reduction} gives
$B^\alpha=(-S_\kappa^\alpha)\oplus(-S_\kappa^\alpha)$.
The diagonal is invariant under $B^\alpha$ and fails to be invariant
under $B$, since $S_\kappa\ne0$ and $0<\theta<\pi$. This proves
\eqref{eq:strict} and forces $\omega(B)=\theta$ by the recovery
argument below the critical angle.

We compute the angular growth of the resolvent. For comparison,
Trefethen \cite[p.~391]{Tre} discusses the doubly exponential
growth along a ray for a rotation of the generator of the fractional
integration semigroup. For our operator we obtain, as $\delta\downarrow0$,
\begin{equation}\label{eq:asymptotic}
 \log M_B(\delta)\sim a(\delta/\kappa),\qquad
 a(v)=\sin v\,\exp\bigl((\pi/2-v)\cot v\bigr).
\end{equation}

For the upper bound let $v=\delta/\kappa$, $\gamma=v-v^3$ and
$q=a(\gamma)>1$ for $v$ small. Writing $u=|\arg(q+i\xi)|$ gives
$\Real\log(q+i\xi)=\log q-\log\cos u$. Since
\[
 \max_{0\le u<\pi/2}\big(u\cot\gamma+\log\cos u\big)
   =(\pi/2-\gamma)\cot\gamma+\log\sin\gamma=\log q ,
\]
the absolute argument of $\log(q+i\xi)$ is at most $\gamma$.
The maximum occurs at $u=\pi/2-\gamma$. The numerical range of
$D_qS_\kappa D_q^{-1}$ is thus in $\Sigma_{\kappa\gamma}$
for small $v$. Apply the numerical range estimate separately to
the two rotated summands and undo the similarity. This gives
\[
 M_B(\delta)\le \frac{e^{a(\gamma)}}{\sin(\delta-\kappa\gamma)} .
\]
Here $\delta-\kappa\gamma=\kappa v^3$ and
$(\log a)'(v)=-(\pi/2-v)/\sin^2v$, so $a(\gamma)/a(v)\to1$.
This proves the upper bound in \eqref{eq:asymptotic}.

For the lower bound put
\[
 z=\exp\bigl((\pi/2-v)(\cot v-i)\bigr),\qquad
 w=(\log z)^{-\kappa},\qquad f(t)=e^{zt}.
\]
Then $\Real z=a(v)$, $\arg w=\delta$ and
$|w|=(\sin v/(\pi/2-v))^\kappa$. For small $v$ we have $a(v)\ge2$.
By \eqref{eq:laplace}, for $0<t<1$,
\[
 |((wI-S_\kappa)f)(t)|
 =\left|\int_t^\infty e^{-z(s-t)}k_\kappa(s)\,ds\right|
 \le e^2\int_0^\infty e^{-2s}k_\kappa(s)\,ds
 =\frac{e^2}{(\log 2)^\kappa}.
\]
At $\lambda=e^{i\theta}w$ the first summand therefore gives
$M_B(\delta)\ge e^{-2}(\log 2)^\kappa |w|\,\|f\|$.
Since $\|f\|^2=(e^{2a(v)}-1)/(2a(v))$ and
$a(v)\sim (v/e)\exp(\pi/(2v))$, this proves
\eqref{eq:asymptotic}. In particular
\[
 \lim_{\delta\downarrow0}\delta\log\log M_B(\delta)=\frac{\pi\kappa}{2}.
\]
Given $C>0$, taking $0<\kappa<2C/\pi$ proves the assertion
following \eqref{eq:scale} for $p=1$.

Both coordinate subspaces of this example are invariant under $B$.
Thus the change of lattice in \eqref{eq:strict} leaves the original
existence question open at the critical angle. More precisely, let
$\Theta_\alpha$ consist of the sectorial angles of transitive
quasinilpotents with an intransitive $\alpha$th power.
Theorem~\ref{th:main} and the recovery argument give
\[
 (\pi/\alpha,\pi)\subseteq\Theta_\alpha\subseteq[\pi/\alpha,\pi).
\]
By Proposition~\ref{prop:endpoint}, any example realizing the left
endpoint must have a divergent integral in \eqref{eq:loglog}.

\section{Invariant relations for the associated block operators}\label{sec:relations}

The interchange of coordinates in the introduction is the case $R=I$
of the block operator studied by Foia\c{s}, Jung, Ko and Pearcy
\cite{FJKP},
\[
 A_R=\begin{pmatrix}0&I\\R&0\end{pmatrix},\qquad A_R^2=R\oplus R.
\]
Both coordinate subspaces are invariant under $A_R^2$. Since
$A_R(x,Ux)=(Ux,Rx)$, the graph of a bounded operator $U$ is
$A_R$-invariant exactly when $U^2=R$. For the diagonal this means $R=I$.

Contino and Gallardo-Guti\'errez \cite[Theorem~3.4]{CG2} view closed
$A_R$-invariant subspaces as linear relations. In particular, $R$ is
intransitive exactly when some proper closed invariant relation $L$
contains a nonzero vector $(0,y)$, which no graph can contain.
Indeed $\{y:(0,y)\in L\}$ is closed and $R$-invariant by $A_R^2=R\oplus R$.
If it were all of $H$, applying $A_R$ would give $L=H\oplus H$.
Conversely, a nontrivial closed $R$-invariant subspace $M$ gives
$L=M\oplus M$.

Let $T$ be as in Theorem~\ref{th:main}. Write $G(U)=\{(x,Ux):x\in H\}$
for the graph of a bounded operator $U$ and put
\[
 B_s=A_{T^s}=\begin{pmatrix}0&I\\T^s&0\end{pmatrix},\qquad
 \mathcal L_s=\Lat(B_s)\setminus\{\{0\},H\oplus H\}\qquad(s>0).
\]
Since $(T^{s/2})^2=T^s$, both $G(\pm T^{s/2})$ belong to
$\mathcal L_s$. This holds even for $s\omega(T)\ge\pi$, as the
product law does not require $T^s$ to be sectorial.

\begin{corollary}\label{cor:relations}
For every $s>0$,
\[
 \mathcal L_s=\{G(T^{s/2}),G(-T^{s/2})\}
 \quad\Longleftrightarrow\quad s\notin\alpha\N .
\]
For any two distinct $s,t>0$,
\[
 \mathcal L_s\cap\mathcal L_t\ne\varnothing
 \quad\Longleftrightarrow\quad s,t\in\alpha\N .
\]
Moreover, $\bigcap_{s\in\alpha\N}\mathcal L_s\ne\varnothing$.
\end{corollary}

\begin{proof}
Choose a common nonzero proper closed invariant subspace $M$ for
the exceptional powers of $T$. Then $M\oplus M$ belongs to
$\mathcal L_s$ for every $s\in\alpha\N$. It contains nonzero vectors of
the form $(0,y)$, so it is neither of the two graphs.

For $s\notin\alpha\N$ set $R=T^s$ and $U=T^{s/2}$. By
Theorem~\ref{th:main}, $R$ is transitive and
$U\in\mathcal A(T)=\mathcal A(R)$.
We use the argument of Foia\c{s}, Jung, Ko and Pearcy
\cite[Proposition~2.2]{FJKP}. Each $N\in\mathcal L_s$ is invariant
under $B_s^2=R\oplus R$ and hence under $U\oplus U$. Thus
\[
 \bigl(B_s\pm(U\oplus U)\bigr)N\subseteq N\cap G(\pm U).
\]
The map $x\mapsto(x,\pm Ux)$ is an isomorphism from $H$ onto
$G(\pm U)$ intertwining $R$ and the restriction of $R\oplus R$.
Consequently each intersection is zero or the entire graph. The sum
of the two graphs is $H\oplus\operatorname{ran}U$, which is dense
since $R=U^2$ has dense range. As $N$ is proper, one intersection
is zero. The displayed inclusion then puts $N$ inside the opposite
graph. As $N$ is nonzero, it equals that graph.

Every $T^s$ is quasinilpotent by Section~\ref{sec:reduction} and
injective because $T$ is injective and $T^n=T^{n-s}T^s$ for $n>s$.
For $s<t$, $T^s-T^t=T^s(I-T^{t-s})$ is therefore injective.
If one exponent, say $s$, is nonexceptional, a shared subspace must
be $G(\pm T^{s/2})$. Invariance under $B_t$ would force
$T^t=(\pm T^{s/2})^2=T^s$, a contradiction. See also
\cite[Corollary~2.3]{CG2} applied in both orders.
\end{proof}

For the rest of this section, fix a common nonzero proper closed
invariant subspace $M$ for the exceptional powers of $T$.
A closed subspace $E$ is weakly invariant for a relation $L$ if
$E\cap\operatorname{dom}L$ is dense in $E$ and every $x$ in this
intersection admits $y\in E$ with $(x,y)\in L$. By
\cite[Theorem~7.1]{CG2}, $T^s$ is intransitive exactly when
\emph{some} $L\in\mathcal L_s$ has a nontrivial closed weakly invariant
subspace. For $G(U)$ weak invariance means $UE\subseteq E$. Thus
$G(\pm T^{s/2})$ admit such a subspace exactly for $s\in2\alpha\N$,
by Theorem~\ref{th:main}. At $s=\alpha$ neither graph does, whereas
$M$ is weakly invariant for $M\oplus M$.

For bounded $R$, the map $L\mapsto\overline{L^k}$, with $L^k$
the $k$-fold composition, sends nontrivial closed invariant relations
of $A_R$ to those of $A_{R^k}$ \cite[Theorem~7.3]{CG2}. It need
not be onto, as shown for $R=-I$, $k=2$ in \cite[Example~2]{CG2}.
For $R=T^s$ with $s\notin\alpha\N$, Corollary~\ref{cor:relations}
gives the entire image in $\mathcal L_{ks}$ for every $k\in\N$,
\[
 \overline{G(\pm T^{s/2})^k}=G\bigl((\pm1)^k T^{ks/2}\bigr).
\]
For even $k$ the image omits $G(-T^{ks/2})$, and for $ks\in\alpha\N$
it omits $M\oplus M$. If $k$ is odd and $ks\notin\alpha\N$, the two
graphs are distinct and exhaust the target by
Corollary~\ref{cor:relations}. Thus, for $s\notin\alpha\N$, the map
is onto exactly when $k$ is odd and $ks\notin\alpha\N$.

\appendix
\section{Resolvents and supports of delayed blocks}\label{app:blocks}

We prove the resolvent estimate and the support criterion
\eqref{eq:end} used in Section~\ref{sec:blocks}, following
\cite[Lemmas~2.1 and 5.1]{KL}. For the support criterion we estimate
the delayed products directly by positive kernels.
Remove the phase and write $B=U+R$, with $U=cJ^b$ and $b=1/l$.

To estimate the resolvent, we first consider $U$ alone.
The beta integral gives $J^sJ^t=J^{s+t}$, and Young's inequality gives
$\|J^s\|\le L^s/\Gamma(1+s)$ for $s,t>0$. Thus $U$ is quasinilpotent.
Cutting away a strip of width $\varepsilon$ along the diagonal leaves
a Hilbert--Schmidt kernel with error at most $c\varepsilon^b/\Gamma(1+b)$,
so $B$ is compact. The operator $G(z)=(I-zU)^{-1}$ is causal by its
entire power series. Fix a common delay $\delta>0$ for $R$. The operator $G(z)R$
maps $L^2(a,L)$ into $L^2(a+\delta,L)$, interpreted as $\{0\}$
if $a+\delta\ge L$. For $N\delta\ge L$, $(G(z)R)^N=0$, and factoring $I-zB$
on the left by $I-zU$ gives
\[
 (I-zB)^{-1}=\sum_{k=0}^{N-1}(zG(z)R)^kG(z).
\]
In particular $B$ is quasinilpotent. By \eqref{eq:four}, $G$ is
bounded off every larger closed sector about the positive real axis.
Each smooth output vector $u$ of a rank-one term in $R$ satisfies
$u=J^bJ^{1-b}u'$. Thus $R=UH$ for a bounded finite-rank operator $H$ and
$zG(z)R=(G(z)-I)H$ is bounded there as well. This proves the
resolvent bound for the unrotated block. A scalar rotation changes
only the central direction.

We next prove \eqref{eq:end}. Take $a=\inf\supp f$, $a'=\sup\supp g$
and $d=a'-a>0$. Use a common
delay $0<\delta<d$, decreasing it if necessary. For zero extensions,
\[
 h(t)=\int_\R f(s)\overline{g(s+t)}\,ds
     =(f(-\cdot)*\overline g)(t)
\]
is continuous by continuity of translations on $L^2$. By the Titchmarsh
convolution theorem applied after reflection \cite[Theorem~1.1]{Ran},
$\sup\supp h=d$. By Fubini,
\[
 \Gamma(n)\ip{J^n f}g=\int_0^d t^{n-1}h(t)\,dt,\qquad n\ge1.
\]

For $s\ge0$ let $T_s$ be right translation by $s$ with zero filling.
It commutes with each $J^v$ for $v>0$. The kernel of $c^{-1}R$ is bounded
and supported where the output variable exceeds the input variable by at
least $\delta$. Thus $|c^{-1}Rv|\le M T_\delta J^1|v|$ for a constant $M$.
Expand $(c^{-1}B)^{ln}$. The word without $R$ is $J^n$, since $bl=1$. A word with
$k\ge1$ occurrences of $c^{-1}R$, applied to $f$, is bounded in modulus by
\[
 M^k T_{k\delta} J^{n+(1-b)k}|f| .
\]
Indeed the $ln-k$ remaining factors contribute order $b(ln-k)$
and the delayed factors contribute order $k$. Pairing with $g$ gives
zero for $k\delta\ge d$. Otherwise the modulus of
the pairing is at most
\[
 M^k\|f\|\|g\|\,\frac{(d-k\delta)^{n+(1-b)k}}
                         {\Gamma(1+n+(1-b)k)} .
\]
Indeed only kernel differences between zero and $d-k\delta$ contribute,
so Young's inequality applies with this truncated kernel.

If $\ip{B^{ln}f}g=0$ for every $n\ge1$, the pure word would be
cancelled by the others. For each $k$ there are at most $(ln)^k$ words.
Only $k<d/\delta$ contribute, and
$\Gamma(n)/\Gamma(1+n+(1-b)k)\le 1/n$ for $n\ge1$.
Multiplying by $\Gamma(n)$ thus gives constants $C,N_0$ independent of $n$
such that
\[
 \left|\int_0^d t^{n-1}h(t)\,dt\right|
              \le C n^{N_0}(d-\delta)^n.
\]
The Laurent series of $\int_0^d h(t)/(z-t)\,dt$ at infinity therefore
converges for $|z|>d-\delta$. It agrees with the integral for $|z|>d$. By analytic continuation
through the upper and lower half-planes separately, it represents the
integral on both sides of $(d-\delta,d)$.
Its value at $v-i\varepsilon$ minus its value at
$v+i\varepsilon$, divided by $2\pi i$, tends to zero for $v$ in that
interval. The same expression is the Poisson integral of
$h\mathbf{1}_{(0,d)}$ and tends to $h(v)$. This contradicts
$\sup\supp h=d$, proving \eqref{eq:end}.

\section*{Funding}

Daniel Kmita was supported in part by the Coordena\c{c}\~ao de
Aperfei\c{c}oamento de Pessoal de N\'ivel Superior -- Brasil (CAPES) --
Finance Code~001. Carlos Lizama was supported by the Agencia Nacional
de Investigaci\'on y Desarrollo (ANID), Chile, through the Fondo Nacional
de Desarrollo Cient\'ifico y Tecnol\'ogico (FONDECYT), grant~1260057.

\section*{Declaration of generative AI use}
OpenAI's ChatGPT was used in developing and checking mathematical
arguments, locating references and preparing the manuscript.
In particular, the derivation of the log-log criterion and the analysis
of the examples in Section~\ref{sec:critical} were assisted by
OpenAI's Codex (GPT-6). The authors take responsibility for the
mathematical arguments, the references and the text.

\end{document}